\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\usepackage{url}
\usepackage[hidelinks,bookmarks=true,bookmarksnumbered=true,bookmarksdepth=2,linktoc=all,pdfauthor={Xu Ziheng},
 pdftitle={A certified lower bound for three-dimensional Coulomb Jellium}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}
\newcommand{\eJ}{e_{\mathrm{Jel}}}
\title{\vspace*{.09\textheight}A certified lower bound for three-dimensional Coulomb Jellium\\
\large Geometric prices and a strict gap to pure radial screening}
\author{Xu Ziheng\\[3pt]
\small\href{mailto:2740312534@zju.edu.cn}{\texttt{2740312534@zju.edu.cn}}\\[1pt]
\small ORCID: \href{https://orcid.org/0009-0002-8600-5189}{\texttt{0009-0002-8600-5189}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a computer-assisted lower bound for classical three-dimensional
Coulomb Jellium with density one and interaction \(1/r\). For neutral
cubes, with point locations minimized over all of space before taking
the lower limit per particle over integer volumes, the bound is
\(\eJ\ge -1.448053927420\).
The proof separates a positive-type full neutral field from a short-range
pair ledger. An interior stability estimate justifies geometric prices
on local neighborhoods. The remaining pair energy pays three explicit
real-space credits, with no reuse of the same residual contribution.
Finite numerical inequalities are certified over their continuous domains
and tails using the supplied rational tables
and the Python standard library. The body-centered cubic
lattice is a trial comparison; the lower bound does not identify a
minimizing structure. An independently validated dual witness also
bounds the cost of pure radial positive-type screening from below
by \(1.448091799880\), giving a strict separation in the specified
class. The improved physical bound increases the guaranteed gap
to \(0.000037872460\).
An independent cold build verified both theorems in Lean 4.16.0
(Appendix~\ref{sec:replay}), and separate Python checks
independently verify the finite rational arithmetic.
Theorem~\ref{thm:physical} and the separation in
Theorem~\ref{cor:strict-separation} use four explicit inputs from the
published Musin--Tarasov results on optimality and contact geometry
for 13 and 14 points, while the pure-screening floor requires none.
\end{abstract}
\clearpage
\pdfbookmark[1]{Contents}{contents}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}
Classical Jellium consists of point charges in a uniform neutralizing
background. We use density one, potential \(1/r\) and one contribution
per unordered pair. For a cube of volume \(N\) we minimize over all
\(N\) sites in space and take the lower limit of the energies per particle as the integer
volume tends to infinity. The estimates need no existence theorem for the thermodynamic limit.
Lewin, Lieb and Seiringer \cite[Theorem~1]{LewinLiebSeiringer}
identify this limiting energy per particle with the periodic Jellium
and classical uniform electron gas energies. Combining their Theorem~1 with Eq.~(10) gives
the direction \(e_{\rm Jel}\le e_{\rm BCC}\), quoting approximately
\(-1.4442\). Section~\ref{sec:obstructions} gives a separate Ewald
enclosure of the trial value near \(-1.4442307515\).
Muratov and Novaga \cite[Theorem~1]{MN} report optimality of BCC
among covolume-one Bravais lattices; their Eq.~(12) counts twice
our energy. A lattice comparison does not settle the unrestricted
minimum.

For comparison, the classical ball bound of Lieb and Narnhofer
\cite{LN} is \(e_{\rm Jel}\ge -\frac35(9\pi/2)^{1/3}\), about
\(-1.45079\); see also \cite[Eq.~(17)]{FLS}.
Two recent accounts in the same units report lower bounds of
\(-1.448178733\) by shell smearing \cite[Result~2]{GSI} and
\(-1.448128411828\) by a Laguerre--Gamma construction
\cite[Theorem~1.3]{Eriksson}. They also describe obstructions,
respectively for radial signed smearing measures of mass one, finite
second moment and finite potential at zero, subject to spectral and
potential inequalities \cite[Theorem~4 and Result~5]{GSI} and for
a two-point cone with \(O(r^{-4})\) decay at infinity of the
deficit and the analogous decay in frequency of the transform
\cite[Definition~2.1 and Theorem~1.4]{Eriksson}.
Our construction allows a signed pair remainder by using local
geometric information.

An earlier manuscript \cite{PriorScreen} already separated a physical
bound from the optimum of pure radial screening. For real continuous
radial positive-definite \(f\) on \(\mathbb R^3\) with integrable
\(q=1/r-f\) nonnegative off the origin, the comparison cost is
\(J(f)=(f(0)+\int_{\mathbb R^3}q)/2\). That manuscript compared the
physical cost \(1.448089485043\) on integer side lengths with the
floor \(1.448091799880\) for \(\inf_f J(f)\). We retain its dual
witness and conservative floor, but obtain the physical cost
\(1.448053927420\) for the lower limit over all integer volumes.
Thus the guaranteed separation of the displayed endpoints increases
from \(2{,}314{,}837\) to \(37{,}872{,}460\) units of \(10^{-12}\).
The gain is entirely on the physical side.

There are two distinct obstacles in improving a lower bound by
screening. One must prove positivity of a full-field quadratic form
without removing the background or making an assumption about the
minimizer. One must also control the usable short-range pair remainder:
a local bound at a star cannot simply be paid independently at every
site if the sites reuse the same edges. We handle the first issue by
an explicit signed filter with positive-type residual; the analytic
bounds for the resulting origin and the radial tail are checked over
the required domains. We handle the second by obtaining a bulk hard
core from stability and tracking the directed incidence counts of
each permitted price. A final proof of the real credits accounts
separately for a volume-overlap deduction, a forced exterior annulus,
and a shared-chord credit.

\section{Main Results}\label{sec:theorem}
Let \(\Lambda=[0,L]^3\), with \(N=L^3\) a positive integer.
Write \(v(y)=1/|y|\), \(r_{ij}=|x_i-x_j|\),
\(n=\sum_{i=1}^N\delta_{x_i}\), \(b={\bf1}_{\Lambda}\,dy\),
and \(\mu=n-b\). Write
\(D_h(\nu,\xi)=\iint h(y-z)\,d\nu(y)\,d\xi(z)\)
when the integral exists. Define
\[
 E_v=\sum_{i<j}v(x_i-x_j)-D_v(n,b)+\tfrac12D_v(b,b),
 \qquad E_N=\inf_{X\ {\rm injective}} E_v(X).
\]
Here \(X:\{1,\ldots,N\}\to\mathbb R^3\) ranges over all placements,
including sites outside the cube. Excluding collisions is equivalent
to assigning them infinite energy. For \(N=1\) only the pair sum
vanishes. Define
\[
 \eJ=\liminf_{\substack{N\to\infty\\N\in\mathbb N}} E_N/N,
 \qquad L=N^{1/3}.
\]
The side length need not be integral, and the value at \(N=0\) has no
effect on the lower limit. A distinct trial placement and
\(E_N\ge -NC-(K_0+K_1)L^2\) from \eqref{eq:finite-close} give
finite \(E_N\).

\begin{theorem}[Physical lower bound]\label{thm:physical}
In the above normalization,
\[
 \eJ\ge -1.448053927419448491963052 .
\]
Rounding the certificate cost upwards to twelve places gives
\(\eJ\ge-1.448053927420\).
\end{theorem}
Together with the BCC trial in Section~\ref{sec:bcc-trial}, this gives
\(-1.448053927420\le\eJ\le e_{\rm BCC}\simeq-1.4442307515\).
The physical proof uses the two optimality results and two contact
conditions of Section~\ref{sec:mt} and Appendix~\ref{sec:replay}.

Let \(v(x)=|x|^{-1}\) and let \(\mathcal F\) be the class of
real, radial, continuous positive-type functions \(f\) on
\(\mathbb R^3\) for which \(q=v-f\) lies in \(L^1(\mathbb R^3)\)
and is nonnegative away from the origin. Positive type here means
positive semidefiniteness of \((f(x_i-x_j))_{ij}\) for every finite
list of points. Set
\[
 J(f)=\tfrac12\bigl(f(0)+\int_{\mathbb R^3}(v-f)(x)\,dx\bigr).
\]
Lists may contain repetitions and the quadratic forms use arbitrary
real coefficients. The value assigned to \(v\) at zero in the integral
is immaterial.

\begin{theorem}[Pure screening and strict separation]\label{cor:strict-separation}
For every \(f\in\mathcal F\), the standard screening bound
\(\eJ\ge-J(f)\) follows from \(D_f(\mu,\mu)\ge0\) and the
nonnegative integrable remainder off zero \cite{PriorScreen}.
For each such \(f\) we have both
\[
 \begin{aligned}
 J(f)&\ge 1.448091799880,\\
 \eJ&\ge -J(f)+37\,872\,460\cdot10^{-12}>-J(f).
 \end{aligned}
\]
\end{theorem}

\paragraph{Proof architecture.}
Section~\ref{sec:screen-ledger} separates the nonnegative field of the full neutral measure
from a signed remainder. Section~\ref{sec:bulk-stability} proves the interior spacing needed
to use the geometric prices of Section~\ref{sec:pair-prices}. These prices include the
spherical code inputs specified there. Charging each directed edge
once yields \eqref{eq:finite-base}. Section~\ref{sec:real-credits} recovers three disjoint
parts of the remaining budget and passes to the lower limit, proving
Theorem~\ref{thm:physical}. Section~\ref{sec:obstructions} tests the scope of restricted
price families. The independent dual argument in Appendix~\ref{sec:pure-dual} supplies
the pure-screen floor without spherical code inputs, used in Section~\ref{sec:strict-separation} to prove
Theorem~\ref{cor:strict-separation}. All finite decimals in the
construction are rational.

\section{Screening and the base cost}\label{sec:screen-ledger}
\subsection{Construction from rational witnesses}
Use \(\widehat g(k)=\int e^{-ik\cdot y}g(y)\,dy\), with inverse
factor \((2\pi)^{-3}\), and identify radial functions with their
profiles. Put \(x=sr\), \(s=.999824805135299337\), \(\beta=1.37\).
Take the rational coefficients \(c_0,\ldots,c_{144}\), pole numerator
\(p\), and parameters \(h,w\) specified in Appendix~\ref{sec:replay}.
Then \(M=\sum c_j+p=1000000006559249877727211\). Set
\begin{align*}
 B(x)&=\frac{e^{-33x}\sum_j c_j L_j(66x)+p e^{-\beta x}}{M}
       +\frac hM x(1+658x)e^{-658x}\\
     &\quad +w(1+14x)e^{-14x}\bigl(x/4+\sin(10x)/10\bigr),\\
 q_s(r)&=B(sr)/r,\qquad f=v-q_s,\qquad
 W(r)=e^{-20r}\sum_{j=0}^{24} q_j L_j^1(40r)/(j+1).
\end{align*}
The transfer coefficients \(q_j\) are fixed in the same appendix.
The convention is
\[
 L_j^\gamma(z)=\sum_{i=0}^j\binom{j+\gamma}{j-i}\frac{(-z)^i}{i!},
\]
\(L_j=L_j^0\). In particular \(B(0)=1\), \(f(0)=-sB'(0)\).

Write \(B_a\) for uniform probability on the solid ball of radius
\(a\), and \(U_{a,b}=(b^3B_b-a^3B_a)/(b^3-a^3)\).
The first four signed rows \(R_i\) are \(B_a-B_{.175}\) for
\(a=.001,.1,.2,.25\), in order. The last two are
\(U_{.26,.28}-U_{.30,.32}\) and \(U_{.18,.22}-U_{.28,.30}\).
For every weight and direction \((z,u)\) in the Gram decomposition, append two zero coordinates to \(u\).
Include also directions of weights \(.9,.1\), respectively, for
\(m=5,6\): take the alternating maximal minors of
\((\int |y|^{2j}\,dR_i)_{1\le j<m,\,1\le i\le m}\),
normalize to unit \(\ell^1\) norm and zero-pad to six coordinates.
The row factors \(3/(2j+3)\) of the ball moments cancel in this
normalization. Set
\[
 G=\sum z uu^{\mathsf T},\qquad
 \psi=\tfrac14\sum_{i,j}G_{ij}R_i*R_j .
\]
The rational checks of the Gram coefficients give
\(z>0\), \(\sum |G_{ij}|\le2.4\) and absolute coefficient sum
below four after collecting ball pairs. Thus \(\psi\) is supported
in radius \(.64\), with variation below four. Its mass and second
moment vanish by convolution of centered mass-zero rows. Each ball
or shell transform averages \(\sin t/t\in[-1/4,1]\): on
\([\pi,4]\) use \(\sin t\ge\pi-t\), and beyond \(4\) use
\(|\sin t|\le1\). Hence
\(0\le\widehat\psi\le 2.4(5/8)^2<1\) by the Gram form.

\subsection{Positive residual, finite identity, and kernel cost}
Use the transfer exactly once:
\[
 A=W-W*\psi,\qquad q_*=q_s+f*\psi+A,\qquad
 F=(f-W)-(f-W)*\psi .
\]
Then \(v=q_*+F\).

\begin{proposition}[Positive-type screened kernel and cost enclosure]\label{prop:screen-kernel}
The radial kernel \(F\) is continuous and of positive type on \(\mathbb R^3\), and \(q_*=v-F\) belongs to \(L^1(\mathbb R^3)\) with finite absolute first moment. For every finite injective placement \(X=(x_1,\ldots,x_N)\) in \(\mathbb R^3\) with \(\mu=n-b\),
\begin{equation}\label{eq:neutral-identity}
 E_v=\sum_{i<j}q_*(r_{ij})-D_{q_*}(n,b)+\tfrac12D_{q_*}(b,b)
 -\tfrac N2F(0)+\tfrac12D_F(\mu,\mu),
\end{equation}
with \(D_F(\mu,\mu)\ge0\) (without requiring either \(W\) or \(\psi\) to have a spatial sign). Moreover, the kernel cost \(C_{\rm ker}=\tfrac12(F(0)+\int_{\mathbb R^3} q_*)\) satisfies
\[
 10^{24}C_{\rm ker}\in
 [1447575668632805611751192,1447575668632805611751193],
\]
and the tighter working enclosure
\[
 1447575668632805611751192689811
 \le 10^{30} C_{\rm ker}\le
 1447575668632805611751192689813 .
\]
\end{proposition}

\begin{proof}
Let \(K=|k|\), \(X=(K/s)^2\). In units \(4\pi/s^2\), write
\(\widehat q_s=N_q(X)/(M D_q(X))\). Radial Fourier integration
transforms \(x^j e^{-ax}/x\) in these units to
\[
 \frac{1}{\sqrt X}\operatorname{Im}\left[
      \frac{j!}{(a-i\sqrt X)^{j+1}}\right].
\]
For the modulation \((1+ax)e^{-ax}\sin(tx)/(tx)\), the result is
\[
 \frac{8a^3(a^2+t^2+X)}{((a^2+t^2+X)^2-4t^2X)^2},
\]
by the product of sines, including \(t=0\) by continuity.
The \(j\)-th transfer basis function has transform divided by
\(4\pi\) equal to
\(40U_j((K^2-400)/(K^2+400))/(K^2+400)^2\),
where here \(U_j\) is the Chebyshev polynomial of the second kind.
Indeed, summing the unnormalized Laguerre functions against \(z^j\)
gives \((1-z)^{-2}\exp[-20r(1+z)/(1-z)]\); transforming produces
the derivative of \(\frac{40z}{(K^2+400)[(K^2+400)(1+z^2)-2(K^2-400)z]}\),
which accounts for division by \(j+1\).

Write the combined transfer transform divided by \(4\pi\) as
\(V(K^2)/U(K^2)\), \(U(y)=(y+400)^{26}\).
Clearing the positive denominator of
\((\widehat f-\widehat W)s^2/(4\pi)\) for \(X>0\) leaves
\[
 (M D_q-XN_q)U(s^2X)-M s^2X D_q V(s^2X).
\]
All non-Coulomb denominator factors are positive on the closed
ray, since \(a>0\). The degree-181 polynomial above is nonnegative:
the certificate substitutes \(X=512t/(1-t)\), multiplies by
\((1-t)^{181}\), and bisects the Bernstein coefficients at half
intervals until all are nonnegative (233 leaves). Explicitly,
for degree \(n\) and coefficients \(a_i\) in increasing powers
the initial coefficients are \(512^ia_i/\binom ni\);
adjacent averages give the two child arrays along the edges of
the subdivision triangle. Nonnegativity follows from that of
the Bernstein basis, including the endpoints.

At infinity \(B(0)=1\) cancels the leading \(4\pi/K^2\) term,
leaving \(O(K^{-4})\) by the rational formulas. At zero,
\(\widehat\psi=O(K^4)\), so \(1-\widehat\psi\) tends to one,
not zero. The remaining \(O(K^{-2})\) singularity is integrable
in three dimensions. Fourier inversion therefore yields a finite
continuous kernel, agreeing with \(F\) also at zero by continuity,
and
\[
 D_F(\mu,\mu)=(2\pi)^{-3}\int
 (1-\widehat\psi)(\widehat f-\widehat W)|\widehat\mu|^2\,dk\ge0 .
\]
Here the transform of \(v\) follows by taking the distributional
limit of \(4\pi/(K^2+\epsilon^2)\) for \(e^{-\epsilon r}/r\).
The Yukawa transforms are dominated by \(4\pi/K^2\) against
Schwartz tests, so no atom at zero is introduced. At each fixed
\(N\), \(|\widehat\mu|\le2N\) and \(\widehat F\in L^1\)
justify the preceding interchange. In particular
\[
 \tfrac12D_F(\mu,\mu)=\sum_{i<j}F(r_{ij})+\tfrac N2F(0)
 -D_F(n,b)+\tfrac12D_F(b,b).
\]
For distinct sites we thus obtain the finite identity \eqref{eq:neutral-identity}; only the regular diagonal is subtracted, and \(q_*(0)\) is never used.

We next evaluate the self energy and kernel cost. For a radial average against the signed measure \(\psi\), denote the
radius by \(t\) and a fixed axial projection by \(z\). For each pair
of balls of radii \(a,b\) put \(l=|a-b|\), \(d=a+b\).
Their radial convolution density, obtained by integrating the two
intersection caps, is
\[
 \begin{cases}
 3t^2/\max(a,b)^3,&0\le t<l,\\
 3t(d-t)^2(t^2+2dt-3l^2)/(16a^3b^3),&l\le t\le d,\\
 0,&t>d.
 \end{cases}
\]
Thus all moments are rational. For \(r>.64\), angular integration
by substituting the particle distance gives
\[
 r(g*\psi)(r)=\int (r+z)g(r+z)\,d\psi,\quad
 \int z^j\,d\psi=
 \begin{cases}0& j\text{ odd},\\
 \int t^j\,d\psi/(j+1)&j\text{ even}.
 \end{cases}
\]
At the origin use \(g(t)\), not \(g(z)\).
By zero mass and Newton's formula, average the difference
\(1/\max(r,t)-1/r\) against \(\psi\) to obtain \(v*\psi\).
The difference vanishes for \(r\ge t\), and integrates over space
to \(-2\pi t^2/3\); the second-moment cancellation thus gives
\(\int v*\psi=0\) without subtracting divergent integrals.
Also \(\int q_s*\psi=\int W*\psi=0\) by zero mass. The short kernel has finite absolute first
moment by exponential decay and local integrability. Its cost is
\begin{align*}
 C_{\rm ker}&=\tfrac12(F(0)+\textstyle\int q_*)\\
 &=\tfrac12\left[-sB'(0)-(f*\psi)(0)
 +\frac{4\pi N_q(0)}{s^2M D_q(0)}
 +\int W-W(0)+(W*\psi)(0)\right].
\end{align*}
The transfer volume uses \(4\pi(j+2)!/20^{j+3}\) for
\(r^je^{-20r}\). For \((f*\psi)(0)\), the origin calculation
expands \(1-B(sr)\) through degree 335 before division by \(r\),
apart from the rate 658 term. For each polynomial factor of degree
at most 144 the first omitted exponential power is at least 192.
With \(y=33s(.64)\), bound the error by the sum of absolute
polynomial majorants at \(s(.64)\) times
\(4y^{192}/[.64\cdot192!(1-y/193)]\); division is valid termwise
since every omitted power is positive after division. For rate
\(a=658s\) use the endpoint primitive
\(\int_t^\infty u^je^{-au}du=\frac{j!e^{-at}}{a^{j+1}}\sum_{i=0}^j(at)^i/i!\).
Enclose the exponential by adjacent alternating partial sums at
\(at/512\) and nine outward squares. For \(\pi\) use alternating
series in \(16\arctan(1/5)-4\arctan(1/239)\).

For both the transfer and the projected terms below,
the calculation integrates \(Z^j e^{(-a+i b')Z}\) with
\(Z=t,z\) or \(sz\), truncating the exponential at order 340.
For \(Y=.64(a+|b'|)\) the component error is at most
\(4Y^{341}/[341!(1-Y/342)]<10^{-178}\) for the rates used here
(not 658). Thus a floored scaled result \(m\) encloses the true component
between \((m-1)10^{-178}\) and
\((m+2)10^{-178}\). Evaluating the rational expression for \(C_{\rm ker}\)
yields the displayed 24-place and 30-place enclosures (which also cover
the independent 36-place enclosure).
\end{proof}

\begin{remark}[Why the signed remainder matters]\label{rem:signed-remainder}
The radial kernel \(F\) is continuous and of positive type by Fourier
inversion above, and \(q_*=v-F\) is integrable by the estimates below.
If \(q_*\) were nonnegative off zero, then \(F\in\mathcal F\) and
\(J(F)=C_{\rm ker}<1.448091799880\), contradicting
Proposition~\ref{prop:pure-floor}. Thus \(q_*\) is negative somewhere.
It is positive near zero since \(F\) is bounded there. The geometric
prices in Section~\ref{sec:pair-prices} control the negative
contributions in the pair sum.
\end{remark}

\subsection{Spatial minorant and surface estimates}
\begin{lemma}[Spatial minorant for \(q_*\)]\label{lem:spatial-minorant}
The projected transfer satisfies \(A(r)\ge0\) for all \(r\ge 0.68\).
Moreover, for all \(x=sr\ge x_0=0.68269\),
\[
 q_*(r)-A(r)\ \ge\ \frac{s}{Mx}
 \left[e^{-33x}\sum_{i=0}^{144}P_i^*x^i+ p_*e^{-\beta x}\right],
\]
with rational coefficients \(P_i^*\) (multiples of \(10^{-100}\)) and \(p_*>0\) constructed below.
\end{lemma}

\begin{proof}
Subtracting the projected transfer from the original
one gives \(r e^{20r}A(r)\) as a degree-25 polynomial. Lower its
coefficients using the preceding moment enclosures, translate by
\(.68\), and use the same ray test with scale 2 (seven leaves). Thus \(A(r)\ge0\) for \(r\ge.68\).
For \(x\ge x_0=.68269\), with \(Z=sz\) write \(m_j(a,b')=\int Z^j
 e^{(-a+i b')Z}\,d\psi\). If \(d_i\) are ordinary coefficients
of \(\sum c_jL_j(66x)\), take \(P_i^*\) by rounding
\(d_i-\sum_{j\ge i}\binom ji d_j m_{j-i}(33,0)\)
downward to multiples of \(10^{-100}\) after interval evaluation.
For the slow term take a lower bound on \(p(1-m_0(\beta,0))\)
less a reserve of at least
\(4h u(1+658u)e^{-658u+\beta x_0}\), \(u=x_0-.64s\),
using a lower Taylor sum for the reciprocal exponential's
denominator. This gives \(p_*>0\). The reserve pays the entire
shifted fast term since \((658-\beta)u>2\) makes its majorant
decreasing both in the shifted distance at fixed \(x\) and along
the left endpoint \(x-.64s\).

Finally, take \(J_0,J_1,J_2\) bounding \(|m_j(14,0)|\) and
\(Z_0,Z_1\) bounding \(|m_j(14,10)|\) by the sum of absolute
component bounds. After division by \(x(1+14x)e^{-14x}\)
and removal of the positive weight \(w\), the modulation remaining
is at least
\[
 \frac14-\frac1{10x}
 -\frac14\left[J_0+\left(\frac1x+\frac{14}{1+14x}\right)J_1
 +\frac{14J_2}{x(1+14x)}\right]
 -\frac{Z_0+14Z_1/(1+14x)}{10x}.
\]
This follows by expanding the translated polynomial and bounding
the imaginary part by the modulus. The expression increases and is
above \(.0698\) at \(x_0\), so the modulation may be discarded.
\end{proof}

Take a full-space minimizer. Section~\ref{sec:bulk-stability} gives
confinement in the closed cube and global separation \(.68\).
Write \(I_d\) for the sites of depth at least \(d\), and \(I=I_7\).
For \(\rho_p=.34\), put
\[
 V_p=\tfrac{4\pi}3\rho_p^3,\qquad
 B_p=6(1+2\rho_p)^2/V_p.
\]

\begin{proposition}[Surface error and finite-volume base ledger]\label{prop:finite-base}
For any full-space minimizer in \(\Lambda=[0,L]^3\) (\(N=L^3\ge1\)),
\begin{equation}\label{eq:depth-count}
 N-|I_d|\le B_p(1+d)L^2\qquad(d\ge0).
\end{equation}
With the ordered prices of Section~\ref{sec:pair-prices} (ordinary entries
stored in the certificate tables as integer multiples of \(1/320\),
five-tier price in physical length) and the residual pair kernel
\[
 S(r)=q_*(r)-\frac{s}{M}
 \left(\sum_j w_jP_j(sr)+uP_5(r)\right),
\]
there is a finite constant \(K_0\) independent of \(N\) such that
\begin{equation}\label{eq:finite-base}
 E_N\ge -NC_0+\sum_{\substack{i<j\\i,j\in I}} S(r_{ij})-K_0L^2,
 \qquad
 C_0=C_{\rm ker}+\frac{s}{2M}
 \left(\sum_j k_jw_j+181.9636u\right).
\end{equation}
With the integer witness totals
\(\sum_j k_jw_j=925890546976162116964\) and \(u=169235694070419296\),
\[
 10^{24} C_0\in
 [1448053927468053081215646,1448053927468053081215647].
\]
\end{proposition}

\begin{proof}
The disjoint open \(\rho_p\)-balls of sites of depth at most \(d\)
lie in six slabs, each of volume at most
\((d+2\rho_p)(L+2\rho_p)^2\). As \(L\ge1\), this gives \eqref{eq:depth-count},
even if no site survives.

Set \(\mathcal J_m=\int |y|^m|q_*(y)|\,dy\) for \(m=0,1\).
Both are finite: \(q_*=v-F\) is locally integrable, and outside
radius \(.64\) the compactly supported \(v*\psi\) vanishes,
leaving polynomially bounded factors times decaying exponentials.
On translating by \(y\), at most \(B_p(1+|y|)L^2\) sites escape.
The lost volume is
\(N-\prod_{\ell=1}^3(L-|y_\ell|)_+\le \sqrt3 |y| L^2\),
by the union bound on face strips. Integrating these two losses
against \(|q_*|\) gives, without a sign assumption,
\begin{align*}
 \left|D_{q_*}(n,b)-N\int q_*\right|
 &\le B_p(\mathcal J_0+\mathcal J_1)L^2,\\
 \left|D_{q_*}(b,b)-N\int q_*\right|
 &\le \sqrt3\,\mathcal J_1 L^2 .
\end{align*}
The signs in \eqref{eq:neutral-identity} therefore give a volume
term \(-N\int q_*/2\) in addition to \(-NF(0)/2\).

For integer \(j\ge0\), put
\(H_j=\sup_{\max(.68,j)\le r\le j+1}|q_*(r)|\).
Packing the disjoint balls of neighbors at distances in
\([j,j+1)\) into the corresponding thickened annulus bounds the
absolute off-diagonal sum at each site by
\[
 \mathcal P_{\rm pack}=\sum_{j\ge0}H_j
 \frac{(j+1+\rho_p)^3-(j-\rho_p)_+^3}{\rho_p^3}<\infty .
\]
Exponential decay beats this quadratic shell count. Deleting
all pairs meeting the complement of \(I\) thus loses at most
\(8B_p\mathcal P_{\rm pack} L^2\), counting twice only in an upper bound
for the absolute loss. Take
\begin{equation}\label{eq:surface-constant}
 K_0=B_p(\mathcal J_0+\mathcal J_1)
       +\tfrac{\sqrt3}2\mathcal J_1+8B_p\mathcal P_{\rm pack} .
\end{equation}
The stronger interior separation of Section~\ref{sec:bulk-stability} gives \(r>.683\) on \(I\),
hence \(sr>.68269\), unlike the global separation alone.

Use the 425 positive ordinary weights and the additional weight \(u\)
from Appendix~\ref{sec:replay}. All unlisted weights vanish.
Only the tabulated price numerators are divided by 320.
Neither the integer charge \(k_j\) in \eqref{eq:ordered-price}
nor the integer multiplier \(w_j\) carries a factor of 320.
Thus \(\sum_j k_jw_j\) is integral, while the event table stores
\(G(x)=320\sum_j w_jP_j(x)\).
Sum the directed price inequalities of Section~\ref{sec:pair-prices} with these weights.
The aggregate bill is nonnegative, so replacing \(|I|\) by \(N\)
only weakens the lower bound. Converting ordered pairs to unordered
pairs once gives the base cost \(C_0\), and dropping the nonnegative
full-field term in \eqref{eq:neutral-identity} yields \eqref{eq:finite-base}.
Adding the exact rational bill to the 30-place working bounds of
Proposition~\ref{prop:screen-kernel} before rounding outwards yields
the stated 24-place enclosure for \(C_0\).
(Using the displayed 24-place kernel ceiling as input would
overshoot the upper endpoint.)
No bulk subset was assigned its own neutral background.
\end{proof}

\section{Finite minimizers and bulk stability}
\label{sec:bulk-stability}

Our goal is a pointwise separation for true finite minimizers,
not an average over candidate structures. Depth means distance
from the boundary of the cube for a site inside it.
We prove a global core \(0.68\) and the stronger core \(0.683\)
whenever at least one endpoint has depth at least seven.
Write \(\Lambda=[0,L]^3\), \(N=L^3\in\mathbb N\),
\(v(x)=|x|^{-1}\), and \(V_\Lambda=v*{\bf1}_\Lambda\).
The particle energy is a sum over \emph{unordered} pairs.
\subsection{Existence, confinement, and a global hard core}

\begin{lemma}[Confinement and global hard core]\label{lem:global-core}
For every integer \(N=L^3\ge1\), the full-space energy \(E_v\) on \((\mathbb R^3)^N\) attains its minimum \(E_N\), and every minimizer \(X=(x_1,\ldots,x_N)\) lies in the closed cube \(\Lambda=[0,L]^3\) and satisfies
\[
 |x_i-x_j|\ge\pi^{-1/3}>0.68\qquad(i\ne j).
\]
\end{lemma}

\begin{proof}
For fixed other positions the insertion potential of particle \(i\) is
\(h_i(y)=\sum_{j\ne i}v(y-x_j)-V_\Lambda(y)\).
It diverges at collisions and equals \(-|y|^{-1}+O(|y|^{-2})\)
at infinity. It therefore attains a negative global minimum.
The background potential is continuous by local integrability and
translation continuity of the truncated Coulomb kernel. Outside the
closed cube and the other particles the insertion potential is harmonic.
A negative minimum in this connected exterior would make it constant
by the strong minimum principle, contradicting its far field.
Moving each exterior position in succession to an insertion minimizer
cannot increase energy. Compactness and lower semicontinuity on
\(\Lambda^N\) yield a full-space minimizer, and the same principle
confines \emph{every} such minimizer to the closed cube. Boundary
particles are allowed.

Now take any minimizer and any distinct pair at distance \(r\) with axial direction \(u\). Displace the
first point by \(t\omega\) and the second by
\(t(2uu^{\mathsf T}-I)\omega\), with \(\omega\) uniform on the unit
sphere. Both marginals are uniform on a sphere of radius \(t\).
By Newton's theorem the expected interaction with every fixed
particle does not increase. At either moving position the expected
background contribution increases by at most \(2\pi t^2/3\):
at distance \(l\) from the original center the spherical mean is
\(1/\max(l,t)\), by integrating
\((l^2+t^2-2ltz)^{-1/2}\) against \(dz/2\) on \([-1,1]\).
Hence \(4\pi\int_0^t(1/l-1/t)l^2\,dl=2\pi t^2/3\);
the decrease of the average Coulomb kernel is confined to the probe
ball, and integrating it against density at most one gives this bound.
This reasoning includes boundary sites and does not use their Hessians.
The relative displacement is transverse, and the pair expectation is
\[
 \frac12\int_{-1}^1
  \frac{dz}{\sqrt{r^2+4t^2(1-z^2)}}
 =\frac{\arctan(2t/r)}{2t}
 =\frac1r-\frac{4t^2}{3r^3}+O(t^4).
\]
Minimality and \(t\downarrow0\) give \(r\ge\pi^{-1/3}>0.68\) globally.
\end{proof}

In the sequel \(x_i\) denotes a true minimizer, not a constrained optimizer or an arbitrary trial cloud.
The global bound \(\pi^{-1/3}\approx 0.682784\) falls short of the catalogue
threshold \(0.68269/s\simeq0.682810\) by about \(2.6\times10^{-5}\).
The interior bound \(r>0.683\) below bridges precisely this gap.
The bound is not asserted for arbitrary configurations.

\subsection{An interior block inequality}

\begin{proposition}[Interior Hessian block inequality]\label{prop:hessian-block}
Keep boundary particles fixed and let \(H\) be the Hessian of \(E_v\) in the interior particle positions. Then \(0\preceq H\preceq 4\pi I\) and \(H^2\preceq 4\pi H\). For any interior pair \((x_i,x_j)\) at distance \(r=|x_i-x_j|\) with \(u=(x_i-x_j)/r\), \(Q=I-2uu^{\mathsf T}\), and mixed Hessian blocks \(B_{kl}=(I-3u_{kl}u_{kl}^{\mathsf T})/|x_k-x_l|^3\),
\begin{equation}
 \sum_{\substack{k\ne i,j\\x_k\in\Lambda^\circ}}
   \|B_{ki}-B_{kj}Q\|_{\rm F}^2
 \le 32\pi(\pi-r^{-3}),
 \tag{S1}\label{eq:bulk-hessian}
\end{equation}
and each summand satisfies \(\|B_{ki}-B_{kj}Q\|_{\rm F}\ge r_{ki}^{-3}+r_{kj}^{-3}\).
\end{proposition}

\begin{proof}
Away from collisions the background is smooth
inside the cube and \(\Delta V_\Lambda=-4\pi\).
Thus \(H\succeq0\), each diagonal \(3\times3\) block has trace \(4\pi\),
and each mixed block is
\[
 B_{ij}=\frac{I-3uu^{\mathsf T}}{r^3},\qquad
 u=(x_i-x_j)/r .
\]
This block is the negative displacement Hessian of \(1/r\);
the sign and the absence of a factor two are important.
Every block is symmetric, and mixed blocks are traceless.

For \(J_{ab}=e_ae_b^{\mathsf T}-e_be_a^{\mathsf T}\) one has
\(\sum_{a<b}J_{ab}M J_{ab}^{\mathsf T}=\operatorname{tr}(M)I-M^{\mathsf T}\).
Apply this blockwise by conjugating \(H\) with copies of \(J_{ab}\)
on every block. Their sum is \(4\pi I-H\succeq0\).
The block symmetry, not merely symmetry of the full matrix, is used
here. Consequently \(H^2\preceq4\pi H\).

For an interior pair set \(Q=I-2uu^{\mathsf T}\) and use the
three-column matrix having block \(I\) at \(i\), \(-Q\) at \(j\),
and zero elsewhere. Its \(H\)-quadratic trace is \(8\pi-8/r^3\).
Comparing \(H^2\) and dropping the two squares at \(i,j\) yields \eqref{eq:bulk-hessian}.
The matrices \(B_{ki}\) and \(B_{kj}Q\) have opposite determinant
signs. A singular point of the line segment between them provides
a unit vector on which their endpoint images are antiparallel.
Their smallest singular values are \(r_{ki}^{-3}\) and \(r_{kj}^{-3}\).
The norm in each summand of \eqref{eq:bulk-hessian} is therefore at
least \(r_{ki}^{-3}+r_{kj}^{-3}\).
\end{proof}

\subsection{Counting interior points and excluding a shorter pair}

\begin{proposition}[Bulk particle counts and interior hard core]\label{prop:bulk-core}
Let \(\Phi=\sum_i v(\,\cdot-x_i)-V_\Lambda\) and \(\lambda=\max_i h_i(x_i)\). At depth at least \(3\), the smoothed potential satisfies \(\lambda\le\sigma_{0.27}*\Phi\le\lambda+4.681\). Moreover, every particle \(x_i\) of a full-space minimizer at depth at least \(7\) is strictly farther than \(0.683\) from every other particle:
\[
 |x_i-x_j|>0.683\qquad(j\ne i).
\]
\end{proposition}

\begin{proof}
Here are the two sufficient counting estimates and the geometry of
their domains. Put
\(\Phi=\sum_i v(\,\cdot-x_i)-V_\Lambda\),
\(\lambda=\max_i h_i(x_i)\), and \(\mathsf A=2\pi/3\).
Since \(h_i(x_i)\le h_i(y)\le\Phi(y)\) for every \(i\),
relocation implies \(\Phi\ge\lambda\), even though the values at
different sites need not agree. In the particle-free ball of radius
\(d=0.68\) after removing the central charge, the spherical mean of
\(h_i-h_i(x_i)\) is at most \(\mathsf A d^2\) by Newton's formula.
The harmonic majorant with the same boundary data uses the Poisson
kernel \(P_t(z)=(1-t^2)(1+t^2-2tz)^{-3/2}\) with respect to
uniform probability, at relative radius \(t\) and directional cosine
\(z\). Its maximum occurs at \(z=1\).
On each sphere of radius \(a=0.24\) about a particle, the
Poisson bound in the \(0.68\)-ball for the nonnegative subharmonic
function \(h_i-h_i(x_i)\) gives
\[
 \Phi\le\lambda+C,\quad C=7.32,\qquad
 1/a+\mathsf A(0.68)^2\frac{1+a/0.68}{(1-a/0.68)^2}<C .
\]
Outside all the disjoint \(a\)-balls this follows by the maximum
principle. Indeed, if \(\lambda+C<0\), exhaustion first gives \(\Phi\le0\).
Neutrality gives exactly zero average on every sufficiently large
sphere enclosing the cube, forcing equality there. The strong
maximum principle for the subharmonic potential on the connected
complement of the closed balls would then force equality throughout,
contradicting the negative boundary cap.
Inside a ball add at most the spike \((1/|x-x_i|-1/a)_+\), by applying
the subharmonic maximum principle to the self-removed potential.
Average these upper and lower bounds on comparison spheres of
radii \(t=R-a\) and \(t_0\le t-a\) about a center of depth at least
\(t\).
Newton's theorem makes the background increase exactly
\(\mathsf A(t^2-t_0^2)\). Indeed, if \(d_i\) is the distance to the comparison center
and \(S_t(d_i)\) the mean of the spike there, the upper cap
on the larger sphere minus the lower bound on the smaller gives
\[
 \mathsf A(t^2-t_0^2)-C
 \le \sum_i\left[\frac1{\max(t_0,d_i)}
             -\frac1{\max(t,d_i)}+S_t(d_i)\right].
\]
The resulting nonnegative weights vanish at
distance \(\ge R\). Outside the spike band the maximum is
\(1/t_0-1/t\). Within it the combined weight is at most
\(5a/[4(t-a)t]\): writing \(d\) for the displacement between the
center and the spike, the latter's mean is
\((a-|d-t|)^2/(4adt)\) for \(|d-t|<a\), and the Newton difference
is at most \(a/[(t-a)t]\) there. Thus when the same maximum is
valid in the spike band, the open ball contains at least
\[
 \left\lceil
  \frac{\mathsf A(t^2-t_0^2)-7.32}{1/t_0-1/t}
 \right\rceil
 \tag{S2}\label{eq:bulk-count-one}
\]
particles, with the self point included.

A second estimate uses the \(\sigma_{a'}\)-smoothed potential with
\(a'=0.27\), where \(\sigma_t\) is spherical probability.
The bounds \(\lambda\le\sigma_{a'}*\Phi\le\lambda+4.681\)
hold at depth at least 3. For clarity, the ingredients are:
at depth at least \(0.68\), adding
\(\mathsf A(0.68^2-|x-x_i|^2)\) to the self-removed
nonnegative difference gives a harmonic function in its particle
ball. The normalized boundary values are a probability law; its
directional first moment is zero and its second moment lies in
\([1/5,3/5]\), by stationarity and the quadratic term
\((15z^2-5)t^2/2\) in the Poisson expansion. Nonnegativity of
the self-removed difference implies the lower second-moment bound;
the upper bound follows by adding the two perpendicular lower
bounds. The Hermite quadratic interpolant of the Poisson kernel
at \(-3/5\) (value and derivative) and \(1\) (value) is a
majorant by positivity of the third derivative. Its quadratic
coefficient is positive, so the expected value is bounded by that
for masses \(5/8,3/8\) at \(-3/5,1\), respectively. In detail, the expansion is for the harmonic majorant;
the normalized nonnegative difference equals
\(\mathbb E P_t(Z)-1+t^2\). Hence its quadratic coefficient is
\((15\mathbb E Z^2-3)/2\), not the majorant's coefficient.
With \(t=a'/d\), direct rational enclosure gives
\[
 \frac1{a'}+\mathsf A d^2
 \left(t^2-1+\frac{5P_t(-3/5)+3P_t(1)}8\right)<4.52767 .
\]
At radius \(a'\) this gives \(\Phi\le\lambda+4.52767\) on those spheres.

For a fixed \(y\) of depth at least 3 subtract \(\mathsf A|x-y|^2\)
from \(\Phi\) in \(B_2(y)\) outside the \(a'\)-balls. All obstacles
meeting this region have centers of depth at least
\(3-2-a'>0.68\). The harmonic comparison has caps
\(\lambda+4.52767\) on the obstacles and at most
\(\lambda+7.32-4\mathsf A<\lambda\) on the outer boundary.
If \(y\) lies within one of the disjoint obstacles, compare
\(h_i\) directly on that obstacle with the constant
\(\lambda+4.52767-1/a'\), using subharmonicity. This proves the pointwise
bound at \(y\) with the possible central spike. Newton's exact
identity at that same \(y\) is
\[
  (\sigma_{a'}*\Phi)(y)=\Phi(y)+\mathsf A a'^2
    -\sum_i(v(y-x_i)-1/a')_+ .
\]
At a particle interpret this in the self-removed sense, or by
continuity. It cancels the spike at \(y\), not its spherical average,
and \(4.52767+\mathsf A a'^2<4.681\). The constants are checked by directed rational arithmetic.

For \(0<R_0<T\), at depth at least \(3+T\), compare spherical means
of this smoothed potential at \(R_0,T\).
The difference kernel is the convolution of \(\sigma_{a'}\)
with \(1/\max(R_0,|\cdot|)-1/\max(T,|\cdot|)\),
hence nonnegative, at most \(1/R_0-1/T\),
and vanishes at distances \(\ge T+a'\).
The background term is again exact. This gives the open-ball bound
\[
 n(T+a')\ge
 \left\lceil\frac{\mathsf A(T^2-R_0^2)-4.681}{1/R_0-1/T}\right\rceil .
 \tag{S3}\label{eq:bulk-count-two}
\]
The two estimates are alternatives for the same radius, not additive.

Suppose \(x_i\) is at depth at least \(7\) and \(r_{ij}\le b\),
where \(b=0.683\). The partner and every site counted in the
following open balls are interior. At radius \(R_j>b\), each
summand counted in \eqref{eq:bulk-hessian} is at least
\(p_j=(R_j^{-3}+(R_j+b)^{-3})^2\). Both \(i,j\) are in each
prefix count and must be removed. If \(n_j\) is any lower count
including those two, then the sum of squared norm prices is at least
\(\sum_j(p_j-p_{j+1})(n_j-2)\), with \(p_{j+1}=0\) after the final
radius. This is a pointwise sum of nested indicators, not a deduction
of annular counts by subtracting lower bounds.

Use \(R_j=j/20\), \(42\le j\le139\), and the admissible inner
radii on the same \(1/20\) mesh in \eqref{eq:bulk-count-one}.
Where \(T=R_j-a'\le4\), also use \eqref{eq:bulk-count-two}
on that mesh (take \(a'<R_0<T\)) and take the larger valid
count, discarding
nonimproving prefixes beginning with count two. Require \(1/t_0-1/t\ge5a/(4(t-a)t)\) for the first test.
The procedure retains 91 radii, starting at \((2.2,3)\)
and ending at \((6.95,722)\). This is a finite list of exact analytic
mean inequalities. With directed bounds on \(\pi\), the lower
sum exceeds \(0.30731\) and the right side of
\eqref{eq:bulk-hessian} is below \(0.299461\) at \(r=b\).
The latter is increasing in \(r\), so the shorter pair is impossible.
Thus every particle at depth at least 7 is strictly farther than
\(0.683\) from every other particle.
\end{proof}

This is not a new global hard core for pairs whose two ends lie in the boundary strip.

\subsection{How the stability estimate enters the energy proof}
\begin{remark}[Interface with the energy ledger]\label{rem:stability-interface}
Separation by \(0.68\) permits disjoint open \(0.34\)-balls.
Those centered within a fixed depth of the boundary lie in an
\(O(L^2)\)-volume strip after enlargement, so at most \(O(L^2)\)
particles are omitted from any fixed-depth bulk set. In the screened
energy ledger, apply the geometric price inequalities to the bulk
subset, but retain the original signed measure in the field term
and all self and background terms. The excluded pairs in a fixed
range are \(O(L^2)\) by packing, and integrable short-range
tails with a first moment justify the background boundary error.
Specifically, for the point-background term, group centers in
unit-width depth layers with \(O((L+1)^2)\) points per layer.
The sum over layers of the omitted absolute tails is bounded by
\(\int(1+|z|)|q_*(z)|\,dz\), where \(q_*\) is the short-range
remainder. For the background-background term use
\(0\le L^3-|\Lambda\cap(\Lambda-z)|\le \sqrt3 L^2|z|\).
For omitted particle pairs the global core and packing in unit
shells suffice with the verified polynomial-exponential decay of
\(q_*\) away from zero.
The trimmed point cloud is not assumed neutral.

For the actual scaled geometry, with \(s=.999824805135299337\),
it suffices that \(s(0.68286)>0.68269\).
The stronger bulk theorem does not certify new geometry at the
larger scaled distance by itself. No claim about crystallization
is made in this section.

The global separation alone would give only
\(s(0.68)<0.68269\). We apply the scaled prices solely to the
depth-seven set. If that set is empty, its pair sums vanish and the
boundary estimate accounts for all sites.
\end{remark}

\section{Pair prices from neighbor geometry}
\label{sec:pair-prices}

Let \(I\) consist of the sites of depth at least \(7\) in
Section~\ref{sec:bulk-stability}, or any subset of them. Physical distances are \(r\)
and catalogue distances are \(x=sr\), where \(s=0.999824805135299337\).
The weaker bulk premise \(r\ge0.68286\) already gives \(x>0.68269\);
the global \(0.68\) core alone would not suffice. Throughout, a pair
price \(P\) of constant \(k\) means the \emph{ordered} inequality
\[
  k\,|I|+\sum_{i,j\in I,\ i\ne j}P(r_{ij})\ge0 .
  \tag{G1}\label{eq:ordered-price}
\]
A price tabulated in the scaled variable is evaluated at \(x=sr\).
Signs of individual entries may be negative; coefficients multiplying
certified prices are nonnegative. 

\subsection{Two color accounts and their common survivor test}\label{sec:mt}

\begin{lemma}[Exact spherical-code cosine thresholds]\label{lem:mt-roots}
Assuming the published optimality and contact descriptions of
\cite{MusinTarasov13,MusinTarasov14} for \(n=13,14\) unit vectors on \(S^2\)
(including the 16-face list in Appendix~\ref{sec:replay}), among any \(n\)
unit directions in \(\mathbb R^3\) some pair has scalar product strictly
greater than \(h_n\), where
\[
 h_{13}=.542636486829,\qquad h_{14}=.563950300360.
\]
\end{lemma}

\begin{proof}
Repeated directions are harmless. For distinct directions use
Theorem~1 and Figure~1 of each of
\cite{MusinTarasov13,MusinTarasov14}: they identify the
maximizer of the minimum angular distance on \(S^2\).
We derive the algebraic constants rather than round a displayed
angle. In each case write \(\delta\) for that optimal angle,
\(w=\cos\delta\) and \(\alpha=\arccos(w/(1+w))\), the angle of
an equilateral spherical triangle of side \(\delta\).
Here \(0<w<1\): if all off-diagonal Gram entries were nonpositive,
their squares would be at most their negatives, so the sum of all
squares would be at most \(2n\), contradicting the rank-three
lower bound \(n^2/3\).

For thirteen points the remark following Figure~1 of
\cite[p.~3, Remark, and p.~6 before Proposition~3.8]{MusinTarasov13}
gives the following angle chain at the maximizing distance.
Write \(\rho(v)=2\operatorname{arccot}(w\tan(v/2))\) with values in
\((0,\pi)\) for \(0<v<\pi\). Then
\[
 u_5=\rho(\pi/2),\quad u_9=2\pi-2u_5,\quad u_{13}=\rho(u_9),
 \quad \alpha+2u_{13}+\pi/2=2\pi .
\]
Since \(\tan(u_5/2)=1/w\), we have
\(\tan(u_9/2)=-\tan u_5=2w/(1-w^2)\). Thus
\[
 t=\tan(3\pi/8-\alpha/4)=(1-w^2)/(2w^2).
\]
As \(\alpha>\pi/3\), \(t<\tan(7\pi/24)<3/2\), whence \(w>1/2\).
With \(D=\sqrt{1+2w}=\cot(\alpha/2)\), doubling the angle gives
\(2t(D-1)+(1-t^2)(D+1)=0\). Isolating \(D\) and squaring
yields \(p_{13}(w)=0\), where the coefficients in ascending order are
\[
 (1,-8,-12,24,38,8,-12,-24,1).
\]
There is at most one such root in \((1/2,1)\):
\((2+2v)^8p_{13}((1+2v)/(2+2v))\) has constant term
\(-191\) and all other coefficients positive.

For fourteen points, read the planar contact diagram in
\cite[p.~3, Figure~1, right]{MusinTarasov14}. We use its cyclic
face order at the maximizing distance. By irreducibility and the face
rules on pp.~4 and 6 (Proposition~3.2(1--5)), the sectors at each
vertex sum to \(2\pi\), with angles in \([\alpha,\pi)\) and triangle
angles equal to \(\alpha\). Name the outer vertices
\(L,T,R,B\) clockwise from the left. The two other neighbors of
\(L\) are \(P,Q\) (upper, lower), completing a face \(LPXQ\)
with fourth vertex \(X\). The remaining labels in
Appendix~\ref{sec:replay} can be recovered successively from the
triangles \(TAP,BQD\), the face \(TREA\), the triangle \(RFE\),
the faces \(PAUX,XVDQ\) and the triangle \(EFY\). Let the angles at \(L\) in the exterior
face and in \(LPXQ\) be \(a,b\). The rhombus rule of
\cite[Proposition~3.2(5)]{MusinTarasov14} is that opposite
angles coincide and consecutive angles are related by the decreasing
involution \(\rho(v)=2\operatorname{arccot}(w\tan(v/2))\)
on \((0,\pi)\). Indeed the diagonal bisects the two equal angles;
the spherical right triangle at the intersection of diagonals gives
the cotangent product \(w\). Put \(K=2\pi-2\alpha\).
The other faces at \(L\) are two triangles, so \(a+b=K\).
At \(T,B\) two triangles and the exterior angle \(\rho(a)\)
leave \(K-\rho(a)\) for the rhombus incident to \(R\);
at \(P,Q\) the corresponding angle is \(K-\rho(b)\) in the
rhombus incident to \(X\). At each of \(R,X\) there is one triangle,
the opposite angle from \(L\), and these two adjacent rhombus angles.
Thus both \(v=a,b\) solve
\[
 v+2\rho(K-\rho(v))=2\pi-\alpha .
\]
Here \(w>.54\) by the thirteen-point result applied to any subset.
For \(v\) between \(a,b\), put \(c=K-\rho(v)\). Both \(v,c\)
are at least \(\alpha\) and less than \(\pi\): this follows at
the endpoints by the face angles (a shorter diagonal than \(\delta\)
is impossible), and between them by monotonicity.
In fact \(c\ge K-\rho(\alpha)>0\), and
\[
 \cos(K-\rho(\alpha))=1-\frac{8w^2(1+2w)}{(1+w)^4}<1/5
\]
by substitution, since the fraction increases for \(.54\le w<1\).
Using \(|\rho'(v)|=2w/(1+w^2+(1-w^2)\cos v)\) gives
\[
 |\rho'(v)|\ge2w/(1+w)>.70,\qquad
 |\rho'(c)|\ge2w/(1.2+.8w^2)>.75 .
\]
Thus the derivative of the left side is
\(1-2|\rho'(v)\rho'(c)|<0\), forcing \(a=b=\pi-\alpha\).
It follows that \(\rho(c)=\pi/2\), so
\(\cot(c/2)=w\) and \(\cot(\rho(a)/2)=w\sqrt{1+2w}\).
Taking the cotangent of \((c+\rho(a))/2=\pi-\alpha\)
gives \((1-w)\sqrt{1+2w}=2w^2\), hence
\(p_{14}(w)=4w^4-2w^3+3w^2-1=0\).
The latter polynomial is strictly increasing for \(w>0\).

Finally \(p_n(h_n)p_n(h_n+2\cdot10^{-12})<0\) by exact
substitution in both cases. Thus these
strict gates use no decimal approximation to a theorem's angle.
The external inputs are optimality and the numerical consequences
of \cite{MusinTarasov13,MusinTarasov14} at \(\delta_n\), including our
reading of Figure~1 of \cite{MusinTarasov14} as the 16-face list in
Appendix~\ref{sec:replay}. The root isolations are derived here.
\end{proof}

\begin{lemma}[Two-color survivor score bound]\label{lem:marking-count}
With scaled distances \(x=sr\), \(d=0.68269\), and parent data
\((a,b,A,c,k,m,g)\) satisfying \(d<A<a<m\le b\), \(A<c\le g<b\)
and the corner cosine tests below, the unordered arm counts \(G(a,b),G(a,m)\)
and marked exception counts \(E_c,E_g\) on \(I\) satisfy
\[
 2[G(a,b)+G(a,m)]\le 2k|I|+E_c+E_g .
\]
\end{lemma}

\begin{proof}
All distances up to the three-angle price are scaled, in units
\(x=sr\).
Set \(d=.68269\). Write \(G(a,b)\) for the unordered count in
\([a,b)\), and \(O_e\) for the vertices whose distances to both
ends of an unordered pair \(e\) belong to \([a,b)\).
The parent data \((a,b,A,c,k,m,g)\) satisfy
\(d<A<a<m\le b\), \(A<c\le g<b\).
At each root score arms in \([a,m)\) twice and those in
\([m,b)\) once. Thus the total is \(2[G(a,b)+G(a,m)]\).
For each label with cutoff \(c\) or \(g\) count all common centers
on edges below the cutoff, except that in a designated discount
band \([U,c)\) or \([U,g)\), \(U>A\), count only dangerous
centers: the arms there subtend cosine at least \(h_{k+1}\), and
in the \(c\) discount they must both be inner.
Denote the two counts by \(E_c,E_g\).

An arm is called inner in the first interval and outer in the
second. A pair here means two arms at the same root, and the
length tested against a cutoff is the distance between their tips.
Danger refers to the inclusive cosine test, whether or not
a discount is active. For an inner pair below \(c\), mark one endpoint if dangerous or
if neither discount applies at that length. Both labels pay one
each time it is marked. For a pair involving an outer endpoint
below \(g\), mark an outer endpoint if dangerous or if the \(g\)
discount does not apply, paying one from \(g\). Delete the union.
For \(k=12\) the survivors obey the \(h_{13}\) strict upper
cosine test on inner-inner and inner-outer pairs, and the \(h_{14}\)
test on outer-outer pairs. Indeed every unmarked exception passes
the strict danger test; for lengths at least the requisite cutoff
the cosine law has its maximum on the corner pairs of the two
closed radial intervals (holding one radius fixed gives no interior
maximum in the other). Direct substitution verifies these strict corner bounds.
If there are \(i\) inner and \(j\) outer survivors, then
\(i+j\le13\) and \(i+{\bf1}_{j>0}\le12\), so \(2i+j\le24\).
For \(k=13\) we have \(m=b,c=g\), and only \(h_{14}\) is needed,
giving score at most 26. This proves the stated inequality.
The two labels are retained even when their cutoffs agree.
\end{proof}

\subsection{Reversing conflicts and the short-axis tariff}

\begin{proposition}[Ordered prices for catalogue accounts]\label{prop:catalogue-prices}
Under Lemma~\ref{lem:marking-count} and the conflict-reversal, forced-chord,
and angular-variant tests detailed in this section and Appendix~\ref{app:active-geometry},
every active catalogue column defines an ordered price \(P_j\) satisfying \eqref{eq:ordered-price}
with integer constant \(k_j\in\{12,13\}\), of the form
\[
\begin{split}
 &10{\bf1}_{[d,.920)}+9{\bf1}_{[.920,1)}+
 \tfrac{11}{2}{\bf1}_{[1,A)}
 +\tfrac54{\bf1}_{[A,c)}+\tfrac54{\bf1}_{[A,g)}\\
 &\qquad-\tfrac12{\bf1}_{[a,b)}-\tfrac12{\bf1}_{[a,m)}
 +\text{discounts and compensating fees}.
\end{split}
\]
\end{proposition}

We establish Proposition~\ref{prop:catalogue-prices} in the remainder of
this subsection and Sections~\ref{sec:forced-chord}--\ref{sec:angular}.
For an axis of length \(t\in[p,q]\) and cross distances in
\([\ell,M]\), put \(W=M^2-\ell^2,\ L=\ell^2-q^2/4,\
 H=M^2-p^2/4,\ V=(W/p)^2+W^2/(4L)\).
With midpoint heights \(z\) and transverse radii \(\rho\), we have
\(|z|\le W/(2t)<t\) and
\(\ell^2-t^2/4\le\rho^2\le M^2-t^2/4\).
Here \(W<2p^2,L>0\). For azimuth cosine \(\xi\) the squared
distance is between \(2L(1-\xi)\) and \(V+2H(1-\xi)\).
Where needed a sharper rule uses \(B=\rho_1^2+\rho_2^2\):
\[
 (\rho_1-\rho_2)^2+(z_1-z_2)^2
 \le\epsilon(2H-B),\qquad \epsilon=W/(4L)+W/p^2 .
\]
Indeed the squared-radius difference in absolute value is bounded
by both \(W\) and \(2H-B\); also
\(H-\rho_i^2\ge p|z_i|\) and \(\sum |z_i|\le W/p\).
Thus for \(\xi\ge x,\ \epsilon<1-x\) the squared distance is
at most \(2H(1-x)\), strictly so when the upper arm cutoff is strict.

For each account on a long axis \(A\le t<g\) below its cutoff,
remove a vertex per conflict of length \(<A\) among the counted
centers. The survivors number at most five: with
\((\ell,M,p,q)=(a,b,A,g)\), six force an azimuth gap at most
\(\pi/3\) and \(V+H<A^2\). To account for removals reverse about
the short conflict \(f\). Each possible long axis is an unordered
edge of length in \([A,g)\) on \(O_f\). Write \(n=|O_f|\),
\(E\) for the number of such edges. Per account direct short
occurrences plus reverse charges cost at most \(n+E\).
With \((a,b,d,A)\) define
\[
 x=1-g^2/(2L),\quad y=1-(A^2-V)/(2H),\quad
 z_0=1-(d^2-V)/(2H).
\]
Here \(-1<x<y<z_0<1\) and
\(xy+\sqrt{(1-x^2)(1-y^2)}>z_0\).
Two partners on the same side of one direction, with displacements
in \([\arccos y,\arccos x]\), would have mutual cosine above
\(z_0\), impossible. Hence \(E\le n\).

For the sharper short counts put \(W=b^2-a^2<t^2\) and
\(Z=W/(2t)\). If the azimuth cosine is at least \(h\ge0\),
the maximum squared distance is bounded by the maximum of
\(X+Y-2h\sqrt{XY}+(z+z')^2\) on the nine pairs of vertices
\[
 (X,z)\in\{(a^2-t^2/4,0),(b^2-t^2/4,0),
             (b^2-(t/2+Z)^2,Z)\}.
\]
Indeed distance is separately convex in each radius. On a radial
endpoint the squared radius plus squared height is affine on each
half of the height range, and the radius is concave; hence a
maximum occurs at an endpoint there as well. Opposite signs
maximize the axial contribution. All three squared radii and \(Z\)
decrease with \(t\); the transverse expression increases separately
in \(X,Y\) since \(h^2<(a^2-A^2/4)/(b^2-A^2/4)\) in the tests.
Circular pigeonhole and these tests at \(d,.920\) exclude
eleven and ten points respectively, comparing to \(d^2\)
with \(h\) a certified lower bound on the appropriate gap cosine.
For \(1\le t<A\), the tests at 1 give all gaps \(>36^\circ\),
edge gaps \(>60^\circ\), and edge minor arcs shorter than twice
the minimum guaranteed gap. Specifically the general cosine cap
\(z\) is chosen from \(.801,.795\) with \(x>2z^2-1\);
use \(h=1/2\) for the edge test against \(A^2\).
Thus each edge occupies a distinct cyclic gap for \(n\ge3\),
and \(36n+24E<360,\ E\le n\) yield \(n+E\le11\);
smaller graphs are immediate.

Let \(S=G(a,b)+G(a,m)\). After all reversals let \(m_f\)
bound the combined charges allocated to unordered pair \(f\).
Divide \(2S\le2k|I|+\sum_f m_f\) by \emph{two}, obtaining
\(0\le k|I|+\sum_f m_f/2-S\). Only now replace each unordered
sum by half the ordered sum. Thus the coefficient is \(m_f/4\),
and each negative interval contributes \(-1/2\). This gives
the following price in \eqref{eq:ordered-price}:
\[
\begin{split}
 &10{\bf1}_{[d,.920)}+9{\bf1}_{[.920,1)}+
 \tfrac{11}{2}{\bf1}_{[1,A)}
 +\tfrac54{\bf1}_{[A,c)}+\tfrac54{\bf1}_{[A,g)}\\
 &\qquad-\tfrac12{\bf1}_{[a,b)}-\tfrac12{\bf1}_{[a,m)}
 +\text{discounts and compensating fees}.
\end{split}
\]
A long edge costs at most five per active account before
discounting. The two labels together explain the short coefficient
\((n+E)/2\). At \(A\) use the long, not the short, price.

\subsection{A forced chord for each discounted label}\label{sec:forced-chord}

For a dangerous occurrence on an axis of length \(t\ge U\) let
\(h=h_{k+1}\), \(M=m\) for the \(c\) label and \(M=b\) otherwise.
Both arms are strictly greater than
\(\ell_*=hM+\sqrt{U^2-(1-h^2)M^2}\):
the cosine-law upper bound on \(t^2\) is increasing in either
arm since \(a>hM\). Set \(Z=(M^2-\ell_*^2)/(2U)<U/2\).
In coordinates around the axis, the angle at the center has
cotangent \((\rho^2+z^2-t^2/4)/(t\rho)\) by the dot and
cross products. Since \(|z|<Z\) and \(t\ge U\), danger gives
\[
 \rho^2+Z^2-U^2/4>hU\rho/\sqrt{1-h^2}.
\]
Thus \(\rho>\lambda=\sqrt{M^2-(U/2+Z)^2}\), the positive root
obtained at the limiting triangle with sides \(M,\ell_*,U\).
For five survivors use the sharper rule above with \(p=U\),
\(q\) the label cutoff, and \(\ell\le\ell_*\) the applicable
arm floor below. Put \(x=1-A^2/(2H)\). The checks give
\(\cos(2\pi/5)<x<1/2,\ \epsilon<1-x\). Each gap exceeds
\(\alpha=\arccos x\). The largest gap lies in
\([2\pi/5,2\pi-4\alpha)\subset(0,\pi)\), so its chord is in
\([T,Y)\), where
\[
 T\le\lambda\sqrt{(5-\sqrt5)/2},\qquad
 Y^2\ge16Hx^2(1-x^2).
\]
For the lower end use the pentagon angle and the radius floor.
For the upper end the sharp rule now uses
\(x'=\cos(2\pi-4\alpha)\le x\), \emph{not} the exclusion
threshold \(x\). Indeed \(\epsilon<1-x\le1-x'\) and the gap
cosine exceeds \(x'\), so the squared chord is strictly below
\(2H(1-x')=16Hx^2(1-x^2)\).
The two ends use downward and upward rounding, respectively. Any tied
largest gap suffices. Hence in this band the per-label survivor
charge five can be replaced by four plus a chord. Select only one
such chord per axis per discounted label. Reversing about that
chord gives one unordered edge joining the two original tips.
If both labels select the same chord, it still carries two separate
charges; see Appendix~\ref{app:active-geometry}.

For the reverse count on a fixed chord use the preceding lens
notation on slabs \([p,q]\) in its length, with arm range
\([\ell,M_*]\) (replace \(M\) by \(M_*\)). Let \(u\) be the
uniform lower bound for the original axis length \(t\).
Put \(z=1-d^2/(2H)\), \(y=1-u^2/(2H)\). The sharper rule with
\(\epsilon<1-z\) bounds all azimuth cosines by \(z\) and edge
cosines by \(y\). Crucially, the original axis is dangerous at
\emph{both} ends of the selected chord. Average
\(t^2\le(1-h)(r_1^2+r_2^2)+h(r_1-r_2)^2\) over those ends to get
\[
 B\ge t^2/(1-h)-C,\quad
 C=2(W/(2p))^2+q^2/2+h(M_*-\ell)^2/(1-h).
\]
With \(B_0=u^2/(1-h)-C\), a lower bound for the edge cosine is
\(x=1-u^2/B_0\) if \(B_0>u^2\), and
\(x=(B_0-u^2)/(2L)\) otherwise, using respectively
\(2\rho_1\rho_2\le B\) and \(2\rho_1\rho_2\ge2L\).
For the first case use that \(1-t^2/(t^2/(1-h)-C)\)
is increasing in \(t\); for the second, \(B-t^2\ge B_0-u^2\)
and a nonnegative numerator is already sufficient.
Since \(z>0,\ x>2z^2-1\), each edge uses a distinct consecutive
gap, with graphs on at most two vertices trivial.
The verified bands for the number \(J\) of edges are
\[
\begin{array}{c|ccc|c|c}
 &\ell&M_*&u&\text{internal cuts}&J\\ \hline
 \text{ordinary}&1.120&1.173&1.0976&1.32,1.45&4,5,4\\
 \text{wide}&1.099&1.190&1.0976&1.19,1.31,1.48&5,4,5,4\\
 k=13&1.120&1.17965&1.071&1.23,1.38,1.50&5,4,5,4
\end{array}
\]
The wide \(g\) row gives a general upper bound with \(M_*=1.190\)
and first rate five. All nine active wide \(g\) columns satisfy
\(b\le1.18745<1.1875\), so each uses the refinement \(M_*=1.1875\)
and first rate four in Appendix~\ref{app:active-geometry}.
For the ordinary and wide cases all graph gaps exceed \(1.11\)
radians. In the ordinary and wide ranges seeking four, lower bounds on
(general, graph) gaps are \((38^\circ,65^\circ)\) and
\((.6745,1.122)\) respectively. Thus five graph gaps plus
another are impossible. Five filling the circle are excluded by
\(x>\cos(2\pi/5)\) on the low bands or
\(y<\cos(2\pi/5)\) on the high bands. For \(k=13\) graph gaps
exceed \(\pi/3\); use \((.691,1.121)\) and the low-band test
on \([1.23,1.38)\), and the high-band test alone from \(1.50\).
Each label decreases the price by \(1/4\) on its discount band
and pays \(J/4\) on \([T,Y)\). Both charges remain in force
even on overlapping bands. A tight label uses the certified
upper cut rounded up in units of \(10^{-8}\), not a new discount.

\subsection{Angular variants}\label{sec:angular}

In this subsection only, the letters \(L,H\) bound radii,
not their squares. Angular variants replace the \(c\)-discount's single-chord payment, not its
danger predicate. Here \(A\ge1.08,\ U\in\{1.096,1.099\}\),
\(M=1.173\) is an upper bound for \(m\).
The parameter rows are
\[
\begin{array}{c|ccccc}
U&Z&L&H&\gamma&Y\\ \hline
1.096&.0592&1.003&1.037124&1.087&1.72\\
1.099&.0521&1.006&1.03633&1.090&1.72
\end{array}
\]
With absolute height \(z\), danger implies
\(f(\rho,z)=\rho^2+z^2-U^2/4-.6459U\rho\ge0\).
But \(0\le z\le Z_0=(M^2-1.075^2)/(2U)\) and
\(\rho\le R(z)=\sqrt{M^2-(U/2+z)^2}\).
Convexity in \(\rho\), negativity at zero, and convexity of
\(f(R(z),z)\) on \([Z,Z_0]\) with both endpoints negative
show \(z<Z\). Since \(f(L,Z)<0\), this gives \(L<\rho<H\).
The bound \(4Z^2+(H-L)^2+2H^2(1-\cos\phi)\) at
\(\phi=\gamma,2\pi-4\gamma\) is below \(1.08^2,Y^2\)
respectively. Thus all five consecutive gaps exceed \(\gamma\)
and all five chords are shorter than \(Y\).

All 15 active angular columns use \(U=1.099\) and the base angle
\(\theta=1.245\) radians. The gap bound \(\gamma=1.090\) serves
only in the preceding geometric estimate.
For the cuts put \(\pi_{\rm ang}=3.14159265358979<\pi\),
\(\Delta=2\pi_{\rm ang}-5\theta>0\), and
\[q_j=(0,1,2,3,4,5,6,7,8,10,12,16,20)_j/20\]
with indices starting at zero. The cuts \(b_j\), \(0\le j<12\),
satisfy \(b_j^2<2L^2(1-\cos(\theta+q_j\Delta))\).
Assign weight zero below the first cut and \(q_{j+1}\) from
\(b_j\) to the next cut (last end \(Y\)). If none pays one,
each gap is strictly below \(\theta+w\Delta\) for its weight
\(w\), so their sum \(2\pi\) forces total weight at least one.
All cross distances exceed \(1.095\) by the preceding radius and
height bounds. Reverse each chord on \([1.162,1.78]\) using
the four equal slabs with \(\ell=1.095,M=1.173\): the same
degree-two test as for short conflicts with edge range
\([1.090,1.122]\) and \(z_0<\cos(2\pi/10)\) permits at most
nine edges. Thus the price adds \(9w/4\) per chord; no further
factor for orientation is due.

\subsection{The three-angle price actually used}

\begin{proposition}[Five-tier three-angle price]\label{prop:five-tier}
Let \(a_0=1.09\), \(b_0=1.192\), \(m_0=1.141\), and define \(P_5(r)\) in physical length \(r\) by
\[
\begin{array}{c|ccccc}
 r&[0,.93)&[.93,1)&[1,1.04)&[1.04,1.061)&[1.061,a_0)\\ \hline
 P_5(r)&77&38&25&18&8.4 ,
\end{array}
\]
\(P_5(r)=325(r-m_0)^2-13.8324\) on \([a_0,b_0]\), and \(P_5(r)=0\) for \(r>b_0\).
Then on any finite set \(I\subset\mathbb R^3\) with pairwise separation at least \(0.68\), \(P_5\) satisfies the ordered price inequality \eqref{eq:ordered-price} with constant \(k_5=181.9636\):
\[
 181.9636\,|I|+\sum_{i,j\in I,\ i\ne j}P_5(r_{ij})\ge0.
\]
\end{proposition}

\begin{proof}
The triangle price is evaluated at physical \(r\). Select all arms
in the closed interval \([a_0,b_0]\) at each root. Set
\(F_{\mathrm{ang}}=\sum_{\ell=0}^{15}\gamma_\ell P_\ell\),
with nonnegative Legendre weights (unit \(10^{-4}\))
\[
 (9998,27095,35340,31400,18693,5997,0,0,
 1324,1311,454,0,0,0,0,10).
\]
For clarity, the Legendre kernels are positive semidefinite:
the sum of products of members of an orthonormal basis of
degree-\(\ell\) real spherical harmonics is rotation invariant,
hence proportional to \(P_\ell(u\cdot v)\) by the zonal
Legendre equation; its diagonal is positive by integration.
With \(P_\ell(1)=1\), the addition theorem therefore gives an angular sum at least \(0.9998\,n_i^2\)
over the \(n_i\) arms, including the diagonal \(F_{\mathrm{ang}}(1)n_i\).
Here \(F_{\mathrm{ang}}(1)=13.1622\).
The following sign checks use only rational operations. On
each indicated interval, transform the polynomial difference
(upper bound minus test polynomial) to the unit interval and
expand it in the Bernstein basis. Nonnegative coefficients suffice
by positivity of that basis; bisect any inconclusive interval
and repeat. The finite subdivisions of the angular domain give \(F_{\mathrm{ang}}\le0\) for
cosines at most \(1/2\), and the upper bound
\(F_{\mathrm{ang}}'(1/2)(t-1/2)+27(t-1/2)^2\) on the full cosine interval of triangles whose
three sides are near, namely
\([1-b_0^2/(2a_0^2),1-a_0^2/(2b_0^2)]\) by monotonicity
in both arms and the opposite side. The slope is positive; this line passes through zero, not
the strictly negative value \(F_{\mathrm{ang}}(1/2)\).
A far opposite side exceeds \(b_0\) and has cosine at most \(1/2\).
For a near triangle group \emph{all three} vertices before using
\(\sum\cos A\le 3/2\). For example, for angle \(C\) opposite \(z\),
\[
 \cos C-\tfrac12
   =\frac{x^2+y^2-2z^2+(x-y)^2}{4xy}.
\]
The zero-sum part has Euclidean norm at most \(6b_0\) times the norm
of the vector of side deviations from \(m_0\); the squared-difference
part costs at most \(\sqrt3(b_0-a_0)\) times that norm.
Indeed the zero-sum operator on the three squared lengths
is minus three times the projection off constants, and
\(|x^2-m_0^2|\le 2b_0|x-m_0|\). For the other part use
\(\sum_{\rm cyc}(x-y)^2\le3\sum_{\rm cyc}(x-m_0)^2\).
Dividing by at least \(4a_0^2\), then squaring and multiplying by
\(27\), gives \(27(6b_0+\sqrt3(b_0-a_0))^2/(4a_0^2)^2<65\).
Consequently the sum of the three angular upper bounds is at
most \(65\sum_{\rm edges}(r-m_0)^2\).

For each near axis, a six-point azimuth argument bounds the
surviving common near neighbors by five after short conflicts are
removed. The conflict threshold in the final five-tier cut is
\(1.061\), strictly below the near window. It follows from the
coupled axial/radial lens estimates; bounding the largest possible
radii independently of their axial offsets would not justify this
threshold. Each excluded short pair is seen by at most \(H\)
center points and by at most \(\binom H2\) near axes. With \(H=12\)
or \(10\) as appropriate, exact angle caps and conflict debits
give the following sufficient short prices. In ascending bins the
common-center caps are \(12,12,10,10,10\), and the single-angle
caps are \(5.48,2.14,1.40,1.02,.84\). The extra conflict
debit is \(\binom{H}{2}65(.051)^2\) in the first four bins and
zero in the fifth:
\[
\begin{array}{c|ccccc}
 r&[0,.93)&[.93,1)&[1,1.04)&[1.04,1.061)&[1.061,a_0)\\ \hline
 P_5(r)&77&38&25&18&8.4 .
\end{array}
\]
For \(r\in[a_0,b_0]\), \(P_5(r)=325(r-m_0)^2-13.8324\)
and for \(r>b_0\) it is zero. Each triangle contributes twice
at each vertex, and a short opposite edge twice per common
vertex. The integer inequality
\(n_i^2\ge 27n_i-182\) and the angular diagonal give
\(k_5=181.9636\) in \eqref{eq:ordered-price}.
Explicitly, write \(E\) for the unordered near edges, and \(N_e\)
for the number of common near neighbors on edge \(e\). If \(D_f\)
is the single-angle cap and \(H_f\) the common-neighbor cap at
a short edge \(f\), summing the angular inequality gives
\[
 13.8324\,(2|E|)-181.9636\,|I|
 \le 2\sum_{e\in E}65 N_e(r_e-m_0)^2+
       2\sum_{f\ {\rm short}} H_f D_f .
\]
In the first sum use five plus the number of conflicts for \(N_e\);
only the excess pays the worst-case factor \(65(.051)^2\).
After reversing conflicts, moving the near-edge term to the right
gives exactly the claimed ordered-price inequality. The
uniform short prices and the narrower diagnostic with a paid
middle band are alternatives, not additional terms.

Here are details of the two capacity arguments. Write
\(D=b_0^2-a_0^2<.68^2\). For any axis of length
\(t\in[.68,b_0]\), common near neighbors have absolute axial
height \(\le D/(2t)\) and transverse radii in
\([\sqrt{a_0^2-t^2/4},\sqrt{b_0^2-t^2/4}]\).
For a short axis below \(a_0\) use
\((n,t_{\min},R)=(13,.68,1.143)\) or \((11,1,1.083)\),
as applicable. Radii lie in \([.943,R]\); among \(n\)
neighbors two would have squared distance at most
\[
 (D/t_{\min})^2+(R-.943)^2+4R^2\sin^2(\pi/n)<.68^2 .
\]
Use \(x-x^3/6+x^5/120\) at \(x=22/(7n)\) to bound the sine.
This yields the stated capacities 12 and 10. For short
opposite lengths at least \(r_0\) the cosine is at most
\(1-r_0^2/(2b_0^2)\), since \(D<.68^2\) makes both arm
derivatives positive. Test the upper caps on the interval
from \(1/2\) to that value, taking \(r_0=.68\) in the first bin.
The first price below \(.68\) merely extends the function.

For a near axis put \(R=\sqrt{b_0^2-t^2/4}<H=1.061\).
Among six common neighbors two have azimuth gap at most
\(\pi/3\). Write \(z,w\) for their absolute heights and
\(u,v\) for their radii, both at least \(.912\).
Since \(u^2\le R^2-tz-z^2\) and likewise for \(v,w\),
the transverse distance squared is at most
\[
 u^2+v^2-uv
 \le R^2-(2\cdot.912-H)\frac{a_0(z+w)}{2H}.
\]
Indeed both partial derivatives on the radius rectangle are
at least \(2\cdot.912-H\); integrate to \((R,R)\).
The axial distance squared is at most
\((z+w)^2\le(D/a_0)(z+w)\), and
\(D/a_0<(2\cdot.912-H)a_0/(2H)\).
Thus some pair has distance strictly below \(H\).
Removing a vertex per such conflict leaves at most five,
but deletes no term from the angular sum: it only bounds
multiplicity. A conflict with common-neighbor cap \(n\) can
occur on at most \(\binom n2\) near axes, by reversing its
two endpoints with the axis endpoints. This explains the first
four extra debits and why equality at \(H\) bears none.
\end{proof}

\subsection{The certified instance and the neutral energy}

\begin{proposition}[Combined geometric domination]\label{prop:combined-domination}
Let \(F\) denote the screened \emph{spatial} kernel of Proposition~\ref{prop:screen-kernel}
(distinct from \(F_{\mathrm{ang}}\)), \(q_*=v-F\), and
\(M=1000000006559249877727211\). With the 425 positive ordinary weights \(w_j\)
and \(u=169235694070419296\) indexed in Appendix~\ref{sec:replay},
\[
 q_*(r)\ge \frac{s}{M}
   \left(\sum_j w_j P_j(sr)+uP_5(r)\right)
 \qquad (r\ge0.68286),
\]
yielding the nonnegative aggregate geometric cost
\(s(\sum_j k_j w_j+k_5u)/(2M)\) in \eqref{eq:finite-base}.
\end{proposition}

\begin{proof}
The fixed vector has 702 listed addresses and 425 positive
ordinary weights: 245 plain, 43 ordinary two-label, 12 tight
two-label, 69 ordinary \(c\), 26 tight \(c\), 8 ordinary \(g\),
6 tight \(g\), 15 angular-variant and one special \(k=13\) column.
There are 423 positive addresses with parent \(k=12\) and two
with parent \(k=13\). The multiplier \(u=169235694070419296\)
is positive, and all other multipliers vanish.

At each jump of the combined price we check both one-sided
limits and the value assigned at the jump. In
particular \(a_0\) and \(b_0\) use the near formula, and at
\(b_0\) it is negative, so bounding it by the right trace zero
is conservative. At a physical distance \(r\), evaluate the ordinary steps at
\(sr\) and the five-tier price \(P_5\) at \(r\), including at jumps.
The positive/negative sign in bounding exponential products,
quadratic extrema where applicable, and the analytic radial
tail are separately checked. Testing only a mesh or changing
a step to a closed interval without a point check does not suffice.

Apply \eqref{eq:ordered-price} on \(I\) and then divide the
ordered sum by two to return to physical pair energy. The
geometric cost is \(s(\sum_j k_j w_j+k_5u)/(2M)\).
This division is \emph{in addition to} the already specified
normalization of the two catalogue accounts, not a further division of their internal prices. In the energy identity
keep every particle and the original background in
\(D_F(\mu,\mu)/2\).
Only the finite geometric price is restricted to \(I\).
Section~\ref{sec:bulk-stability} gives the surface-order error for the omitted pairs;
the screened self term and the volume term are still those
of the original configuration. Retaining a nonnegative
\(D_F(\mu,\mu)/2\) or dropping it requires the very same whole-frequency
positivity certificate. Any optional positive field payments
and subsequent real-space reserves are separate accounts.
\end{proof}

\section{Three real-space credits and completion of the bound}
\label{sec:real-credits}

We work with the residual pair kernel \(S\) of
Section~\ref{sec:screen-ledger}, not with the Coulomb potential anew.
Let \(I\) be the sites at depth at least seven, so that
\(|I|=N-O(L^2)\); all normalizations below are by the original \(N=L^3\).
All lengths are physical unless explicitly scaled by \(s\).
Write \(V_z=\pi z^3/6\) and
\[
 L_z(r)=(1-r/z)_+^2(1+r/(2z)).
\]
This is the overlap of two balls of diameter \(z\), divided by \(V_z\),
by adding two spherical caps of height \((z-r)_+/2\).
We use two rational lower bounds for \(\pi\), ordered by size:
\[
 \pi_{\rm lo}:=3.141592653589793
 <\pi_{\rm hi}:=3.141592653589793238462643383279<\pi .
\]
Both exceed the shorter lower bound \(\pi_{\rm ang}\) used for the
angular cuts in Section~\ref{sec:angular}. Both follow by expanding \(16\arctan(1/5)-4\arctan(1/239)\)
through respectively 32 and 33 terms for the two arctangents, using
the alternating remainder.

\subsection{The radial inequalities used below}
Define
\[
 D=1.345,\quad \alpha=2.97\times 10^{-10},\quad \lambda_5=4.12\times 10^{-13},
 \qquad T=S-\alpha L_D-\lambda_5P_5.
\]
Here \(P_5\) has physical argument; \(\lambda_5\) is an additional
coefficient, not the weight already included in \(S\).
Use the constants
\[
 \begin{gathered}
 a=1.09,\quad b=1.20,\quad h=1.699,\quad H=2.3,\quad
 \varepsilon=10^{-5},\\
 c=4.70\times 10^{-13},\quad \tau=1.39\times 10^{-12},\quad
 D'=1.635,\quad R'=D'/2,\quad t=.399 .
 \end{gathered}
\]
Let \(C_t(r)\) be the overlap of balls of radii \(t,R'\) at distance
\(r\), divided by \(V_{D'}\), and put
\(w_c=L_{D'}+2C_t,\ w_*=w_c(1.112)>0\).
The subscript distinguishes this weight from the screening transfer.
On \([a,b]\) we have
\[
 2C_t(r)=
 \frac{(R'+t-r)^2\{r^2+2r(R'+t)-3(R'-t)^2\}}{r(D')^3}.
\]
Indeed the cutting plane lies at signed distance
\((r^2+(R')^2-t^2)/(2r)\) from the large center toward the small one;
add the two caps using volume \(\pi y^2(\rho-y/3)\) for height \(y\)
and radius \(\rho\). The overlaps are nonincreasing: slice along
lines parallel to the axis, on each of which two intervals move apart.

\begin{lemma}[Certified radial lower bounds for \(T\)]\label{lem:radial-T}
On the entire bulk ray \(r\ge 0.68286\), \(T\ge0\), with the four refinements
\begin{equation}\label{eq:rc-prices}
\begin{array}{ll}
 T>2\varepsilon & [.68286,a)\ \text{or}\ [b,h],\\
 T\ge cL_{1.4}+(17\tau/3)(w_c/w_*-1)_+ & [a,b),\\
 T\ge\tau & (h,H],\\
 T\ge\eta & [3,5.54],
\end{array}
\end{equation}
where \(\eta=s\nu/(2MXE_{76}(z))\) with \(X=5.54s\), \(z=\beta X<77\), and
\(E_{76}(z)=\sum_{i=0}^{75}z^i/i!+z^{76}/[76!(1-z/77)]\).
Moreover, \(S\ge0\) on \([0.68286,\infty)\).
\end{lemma}

\begin{proof}
For bulk pairs \(r\ge .68286\) by Proposition~\ref{prop:bulk-core}.
We specify the finite proof, including the definition of \(\eta\).
In the notation of the computation, let \(P\) be the integer coefficient
polynomial and \(\nu>0\) the reserved slow coefficient of the envelope. Let \(\mathcal R\) be its integer scale (\(10^{100}\)) and
\(\beta=1.37\). Thus \(P/\mathcal R=\sum_iP_i^* x^i\) and \(\nu=p_*\). Before the nonnegative transfer the envelope of
Section~\ref{sec:screen-ledger} is
\[
 \frac{s e^{-33x}}{Mx}
 \left(\frac{P(x)}{\mathcal R}+\nu e^{(33-\beta)x}\right),\qquad x=sr.
\]
On the paid range the transfer is retained using its lower polynomial
for \(r e^{20r} A(r)\), nonnegative from \(r=.68\) onwards.
After multiplication by \(Mx e^{33x}/s\) this polynomial at \(x/s\)
is multiplied by \(M e^{(33-20/s)x}\); truncating this exponential
at degree 64 is safe by nonnegativity of the polynomial as a function.
The slow exponential is truncated at degree 144. Both lower contributions
are rounded down coefficientwise at scale \(\mathcal R\).

More explicitly, the check subdivides at every ordinary
jump in \(x\), every physical tier boundary, the indicated price
changes, the pivot \(1.112\), and auxiliary rational knots.
On the first two forbidden components it tests \(S\ge .00005\)
and \(S\ge .000025\), respectively; even subtracting
\(\alpha+77\lambda_5\) leaves more than \(2\varepsilon\).
On a near slab the lens and positive-part charges are bounded above
by their left values; the extra signed \(P_5\) charge is retained exactly.
Beyond \(h\) the lens and tier vanish.
Thus the amount to compare against the scaled polynomial is a quadratic
or constant times \(x e^{33x}\). Its sign is bounded using the endpoints
and any interior quadratic minimum. Use the degree-143 exponential sum
below, and above multiply its last term by \(1/(1-76/144)\)
since \(33sH<76\); for an uncertain sign test both polynomials on
the whole slab. Round the cost coefficients upwards after multiplication.
Downward translation followed by interval Horner or subdivided Bernstein
positivity closes 1,759 slabs in 1,775 leaves. The ordinary right traces
and the preceding left traces are both covered. At \(1.192\) the actual
negative tier value is covered even by the larger right trace zero.
The points \(.68286,b\) use the right forbidden rows; \(h\) uses
the closed left row and \(H\) the last paid row. No ordinary jump
coincides with these physical cuts. For the comparison in Section~\ref{sec:pair-prices},
\(S\ge0\) follows from \(T\ge0\) and
\(\alpha L_D+\lambda_5P_5\ge0\): only the negative tier needs
a check. There the latter sum is convex, has negative left
derivative at \(149/125\), and its actual endpoint value exceeds
\(1.95\times 10^{-13}\), by rational substitution.

\paragraph{Endpoint ledger.}
Put \(s=.999824805135299337\) and \(v=-12.987075\).
Write the scaled cumulative price as
\[
 G(x)=320\sum_j w_j P_j(x).
\]
For a step at \(x=k/10^8\), let \(g\) be the preceding sum and \(\Delta_k\) the total signed
entries opening minus those closing, including their weights.
The following triples are left limit, actual value, right limit.
The last column uses F for forbidden, N for near, P for paid far
and L for a chord lost to the cutoff.
\[
\begin{array}{c|rrr|ccc}
 r & P_5^- & P_5 & P_5^+ & - & \text{at} & +\\ \hline
 .68286&77&77&77&\text{--}&F&F\\
 .93 &77&38&38&F&F&F\\
 1 &38&25&25&F&F&F\\
 1.04 &25&18&18&F&F&F\\
 1.061 &18&8.4&8.4&F&F&F\\
 a &8.4&v&v&F&N&N\\
 149/125 &v&v&0&N&N&N\\
 b &0&0&0&N&F&F\\
 h &0&0&0&F&F&P\\
 H &0&0&0&P&P&L
\end{array}
\]
\[
\begin{array}{c|ccc}
 x&G^-&G&G^+\\ \hline
 k/10^8 & g & g+\Delta_k & g+\Delta_k\\
 \text{other}&G(x)&G(x)&G(x)
\end{array}
\]
Here \(x=sr\); the ordinary intervals are left-closed and right-open,
whereas the quadratic tier includes both endpoints. No physical cut
in the table coincides with an ordinary event. In the cost subtracted
to form \(T\), the multipliers of \(G\) and \(P_5\) are respectively
\(s/(320M)>0\) and \(su/M+\lambda_5>0\). Thus at \(149/125\)
the right cost dominates, not equals, the actual one; this would
not justify a positive isolated spike above both traces. At \(h\)
one must use the stronger forbidden estimate, not just the paid one.
The annular estimate is closed at both ends although the neighbor
count uses an open annulus.

All ordinary and tier prices vanish for \(x\ge2\). For the unpaid
tail it suffices to drop the transfer, translate \(P\) to each integer
\(j=2,\ldots,8\), and add the degree-144 lower Taylor polynomial of
\(\mathcal R\nu e^{(33-\beta)x}\) about \(j\).
The same tests cover each unit interval up to 8; at 8 nonnegative
coefficients cover the whole remaining ray. This overlaps the paid
range in coordinate, not in charges. On \([3s,5.54s]\) the analogous
test with only \(\nu/2\) in 21 slabs of width at most \(1/8\) leaves
the other half available. With \(X=5.54s,\ z=\beta X<77\), put
\[
 E_{76}(z)=\sum_{i=0}^{75}\frac{z^i}{i!}
       +\frac{z^{76}}{76!(1-z/77)},\qquad
 \eta=\frac{s\nu}{2MX E_{76}(z)} .
\]
Since \(e^z\le E_{76}(z)\), this is a uniform lower bound for
\(s\nu e^{-\beta x}/(2Mx)\) throughout the closed interval.
\end{proof}

\subsection{Coverage and the exterior annulus}

\begin{proposition}[Coverage and exterior-annulus credits]\label{prop:cov-ann}
With \(D_{\rm cov}=\alpha(1-6/(\pi_{\rm hi}D^3))-\lambda_5\,181.9636/2\) and \(D_{\rm ann}=59\eta/2\), any full-space minimizer in \(\Lambda=[0,L]^3\) satisfies
\[
 \sum_{\substack{i<j\\i,j\in I}}(S-T)(r_{ij})
 \ge N D_{\rm cov}-\alpha(N-|I|),
 \qquad
 \sum_{\substack{i<j;\ i,j\in I\\3<r_{ij}<5.54}}T(r_{ij})
 \ge |I_{13}|\,D_{\rm ann}.
\]
\end{proposition}

\begin{proof}
For equal balls of diameter \(D\) at sites of \(I\), integrate
\(\binom m2\ge m-1\) for their integer multiplicity \(m\)
on \(\Lambda\) itself: every radius here and in the weighted
overlap argument is less than the depth seven. Its volume is \(N\);
consequently
\[
 \frac1N\sum_{i<j;\ i,j\in I}L_D(r_{ij})\ge |I|/N-1/V_D.
\]
By the directed tier bound of Section~\ref{sec:pair-prices} the first
credit, after converting the tier to unordered pairs, is
\[
 D_{\rm cov}=\alpha(1-6/(\pi_{\rm hi}D^3))-\lambda_5\,181.9636/2 .
\]
At finite \(N\) this guarantees at least
\(D_{\rm cov}-\alpha(1-|I|/N)\) per particle, using
\(|I|/N\le1\) for the negative tier allowance.
The kernel still available is precisely \(T\).

At a site of depth at least 13 take spherical averages of
\(\sigma_{.27}*\Phi\) at radii \(R=3.27,J=4.27,U=5.27\).
Subtract from the middle average the inner and outer averages weighted
by \(p=R/(2J)\) and \(1-p=U/(2J)\). All evaluation centers are at
depth at least three, so the difference is at least \(-4.681\)
by Section~\ref{sec:bulk-stability}. The negative background potential
has Laplacian \(4\pi\) here; subtracting \(2\pi |y|^2/3\) leaves a
harmonic function. Smoothing contributes a common constant to the
quadratic part, and
\(J^2-pR^2-(1-p)U^2=-3\), giving background difference \(-2\pi\).
Newton's formula gives the unsmoothed point contribution
\[
 g(r)=\frac1{\max(J,r)}-\frac{p}{\max(R,r)}
             -\frac{1-p}{\max(U,r)} .
\]
It vanishes for \(r\le R\) or \(r\ge U\); between consecutive knots
it is affine in \(1/r\), with peak \(g(J)=1/(2J^2)\).
Spherical averaging by \(\sigma_{.27}\) cannot increase this upper
bound (equality of maxima is not needed), and gives zero outside
the open annulus \(3<r<5.54\), including at both endpoints.
The point sum must be at least \(2\pi-4.681\); hence there are at least
\(\lceil 2J^2(2\pi_{\rm lo}-4.681)\rceil=59\) such neighbors.
All have depth \(>13-5.54>7\). There are \(N-O(L^2)\) eligible
centers and at most two incidences per unordered pair. The second
credit is therefore \(D_{\rm ann}=59\eta/2\) per site of \(I_{13}\).
\end{proof}

\subsection{Short pairs: geometry and incidence counts}

\begin{proposition}[Short-pair weighted-overlap credit]\label{prop:short-credit}
Let \(W_i=\tfrac12\sum_{j\in I\setminus\{i\},\ r_{ij}\le H}T(r_{ij})\), \(Q=\{i\in I:W_i<\varepsilon\}\), \(q=|Q|/N\),
\(A_0=4+2(t/R')^3\), \(B_0=36/(\pi_{\rm lo}(D')^3)\), and
\[
 f_c(q)=c\left(q-\frac6{\pi_{\rm lo}\,1.4^3}\right)
 +\frac{\tau}{6}\left(\frac{17(A_0q-B_0)}{w_*}-132q\right)
 +\varepsilon(1-q).
\]
Then \(D_{\rm short}:=f_c(1)\le f_c(q)\) for all \(0\le q\le1\), and
\[
 \sum_{\substack{i<j;\ i,j\in I\\r_{ij}\le H}}T(r_{ij})
 \ge N f_c(q)-\varepsilon(N-|I|)
 \ge N D_{\rm short}-\varepsilon(N-|I|).
\]
\end{proposition}

We prove Proposition~\ref{prop:short-credit} in this subsection and
Section~\ref{sec:short-credit-finish}.
By \eqref{eq:rc-prices}, any two distinct sites of \(Q\) are either
near (\(a\le r<b\)) or far (\(r>h\)). All arms, centers and chords
in the counting argument below have endpoints in \(Q\).

\paragraph{Near axes.}
An axis of length \(x\in[a,b)\) has at most five common near neighbors.
Write \(z\) for axial position relative to its midpoint and \(\rho\)
for transverse radius. Subtract the squared distances to the poles:
\(2x|z|\le b^2-a^2<a^2\), so the nearer pole has axial distance
at most \(x/2\). The nearer and farther pole tests give
\[
 (0.90)^2<a^2-b^2/4\le\rho^2\le b^2-(x/2+|z|)^2<(1.07)^2.
\]
For two such neighbors let \(\delta=|z_1-z_2|\le(b^2-a^2)/a<.232\).
Their mean squared transverse radius is at most
\(b^2-x^2/4-x\delta/2\), since \(|z_1|+|z_2|\ge\delta\).
An azimuthal gap at most \(\pi/3\) would give squared separation at most
\[
 \delta^2+\tfrac12(\rho_1^2+\rho_2^2)+\tfrac12(\rho_1-\rho_2)^2
 \le b^2-a^2/4+(0.17)^2/2+\delta^2-a\delta/2<a^2 .
\]
For the last comparison test the convex quadratic at \(0,.232\).
This violates the minimum separation in \(Q\), proving the claim
by summing successive azimuthal gaps.

\paragraph{Far chords.}
Common near centers of a far chord lie in a midpoint ball of diameter
at most \(\sqrt{4b^2-h^2}<h\), by the parallelogram identity.
They thus form a near clique. Four centers plus a chord endpoint would
give five points at mutual distances in \([a,b)\). An affine dependence
in three dimensions, split into its positive and negative parts and
normalized, gives two disjoint probability distributions with the same
mean on these points. A side with \(k\) points has variance
\(\sum_{i<j}p_i p_j r_{ij}^2\le b^2(1-1/k)/2\).
For two sides of total size at most five the sum is at most
\(7b^2/12<a^2\) (maximum at sizes two and three). Yet this sum is the
mean squared cross distance, at least \(a^2\). Thus a far chord has
at most three centers, each allowing two orientations, hence at most
six directed uses. This count can occur geometrically: take poles
\((0,0,\pm .9)\) and centers \((.65,0,0),(-.325,\pm .56,0)\).
The pole distance is \(1.8\); the other squared distances belong to
\(\{1.2325,1.229225,1.264225,1.2544\}\subset[a^2,b^2)\).
Hence six shares of \(\tau/5\) would overdraw one tariff.
This tests the distance rules alone, not stationarity or cheapness.

\paragraph{Losses beyond the cutoff.}
At a root with \(d\) near arms, the \(d(d-1)\) ordered pairs of
different arms lose at most \(5d\) to near chords by the near-axis
bound. Of the remaining chords discard those longer than \(H\).
For a fixed arm of length \(x\), a partner of length \(y\) on such
a chord has projection along the negative arm axis greater than
\(Z(x,y)=(H^2-x^2-y^2)/(2x)>0\). For \(k\) partner vectors \(v_i\),
\(y_i=|v_i|\), this forces
\[
 \binom{k}{2}a^2\le\sum_{i<j}|v_i-v_j|^2
 =k\sum_i y_i^2-\Big|\sum_i v_i\Big|^2
 <k\sum_i y_i^2-\Big(\sum_i Z(x,y_i)\Big)^2 .
\]
The right side increases with every length since \(Z\) decreases
in both arguments. The following five upper-endpoint substitutions
all give a right side strictly below \(\binom{k}{2}a^2\), by direct
rational substitution (\(u_0=1.15,\ v_0=1.18\)):
\[
 (v_0;b,b,b),\quad(v_0;u_0,b),\quad(b;b,b,b,b),\quad
 (b;u_0,b,b),\quad(b;u_0,u_0).
\]
Opposite arms of lengths \(1.15,1.15\) still give a paid chord:
only strict excess over \(H\) incurs a loss.
Because \(2u_0=H\), at least one arm qualifies by having length
\(\ge u_0\). Allocate one orientation to each if both qualify,
otherwise both to the qualifying arm. An arm in \([u_0,v_0]\)
has at most two partners, or only one if any is short
(\(<u_0\)); an arm above \(v_0\) has at most three, at most two
if any is short, and never two short partners. Thus assigned losses
are bounded by \(\ell(x)=0,2,3\) on \([a,u_0),[u_0,v_0],(v_0,b)\),
respectively. The number of usable directed chords in \((h,H]\)
is at least
\[
 17d-132-\sum_{\rm arms}\ell(x),
 \qquad d(d-1)-5d-(17d-132)=(d-11)(d-12)\ge0
\]
for every integer \(d\), including zero.

\subsection[A weighted overlap constraint and completion of Theorem 1]{A weighted overlap constraint and completion of Theorem~\ref*{thm:physical}}\label{sec:short-credit-finish}
Use large balls of radius \(R'\) and disjoint small balls of radius
\(t\) at the sites of \(Q\) (\(2t<a\)). For large-ball multiplicity
\(m\), integrate \(\binom m2\ge 2m-3\) off the small balls and
\(\binom m2\ge m-1\) on them. These follow from
\((m-2)(m-3)\ge0\) and \((m-1)(m-2)\ge0\) for integers.
Relative to the first right side the correction \(2-m\) integrates
on each small ball to its own volume minus its intersections with
all other large balls, since it is contained in its own large ball.
Move the latter terms to the left, divide by \(NV_{D'}\) and double.
Only near pairs can intersect since \(R'+t<D'<h\). This gives the
ordered constraint
\[
 X_w=\frac1N\sum_{i,j\in Q;\ a\le r_{ij}<b}w_c(r_{ij})
 \ge A_0q-B_0,\qquad
 A_0=4+2(t/R')^3,\quad B_0=\frac{36}{\pi_{\rm lo}(D')^3}.
\]
This constraint counts incidences, not another energy credit.

An unordered usable far chord pays \(\tau\), sufficient for
\(\tau/6\) per directed use. The near surplus in
\eqref{eq:rc-prices} pays \(17(\tau/6)(w_c/w_*-1)_+\)
per ordered arm, since each pair has two views.
Substitution in the cap formula gives
\(17(1-w_c(u_0)/w_*)>2\) and \(17(1-w_c(v_0)/w_*)>3\).
By monotonicity, in all three bins
\[
 17-\ell(x)+17(w_c(x)/w_*-1)_+\ge 17w_c(x)/w_* .
\]
Summing over roots therefore yields at least
\((\tau/6)(17X_w/w_*-132q)\) per original particle.
The remaining near term \(cL_{1.4}\) contributes at least
\(c(q-6/(\pi_{\rm lo}\,1.4^3))\) by the first overlap
argument on \(Q\), since \(1.4<h\).

These charges use only pairs internal to \(Q\). Sites in \(I\setminus Q\)
retain their own incident halves, giving at least
\(\varepsilon(|I|/N-q)\): on a mixed pair only the noncheap
endpoint contributes its half, the cheap half is discarded. Two
noncheap endpoints contribute exactly one full pair between them.
Consequently the short credit per particle is at least
\(f_c(q)-\varepsilon(1-|I|/N)\), where
\[
 f_c(q)=c\left(q-\frac6{\pi_{\rm lo}\,1.4^3}\right)
 +\frac{\tau}{6}\left(\frac{17(A_0q-B_0)}{w_*}-132q\right)
 +\varepsilon(1-q).
\]
Direct substitution gives \(0<c+(\tau/6)(17A_0/w_*-132)<\varepsilon\).
The affine minimum on \(0\le q\le1\) is \(D_{\rm short}=f_c(1)\);
no convergence of \(q\) or universal cheapness is assumed.
This completes the proof of Proposition~\ref{prop:short-credit}.

\begin{proof}[Proof of Theorem~\ref{thm:physical}]
Let \(\Sigma_I\) denote summation over unordered distinct pairs
in \(I\). We now collect the finite losses. All multiplicity
integrals may use the original cube of volume \(N\): even the
largest radius \(R'=.8175\) is less than the retained depth seven.
By \eqref{eq:depth-count}, at most \(8B_p L^2\) sites are
missing from \(I\), and at most \(14B_p L^2\) from \(I_{13}\).
For coverage we have
\[
 \Sigma_I(S-T)\ge
 \alpha(|I|-N/V_D)-\tfrac12\lambda_5\,181.9636\,|I|
 \ge ND_{\rm cov}-8B_p\alpha L^2 .
\]
Here replacing \(|I|\) by \(N\) in the negative term is conservative.
The annular count gives at least \(|I_{13}|D_{\rm ann}\).
The short-pair argument gives at least
\(N f_c(q)-\varepsilon(N-|I|)\): only the noncheap-site term
loses sites, and \(f_c(q)\ge D_{\rm short}\) for every \(q\),
including when \(Q\) is empty. Thus put
\begin{equation}\label{eq:credit-constant}
 K_1=8B_p(\alpha+\varepsilon)+14B_pD_{\rm ann}.
\end{equation}
Coverage has already been removed in forming \(T\).
Its two remaining uses, \(r\le2.3\) and \(3<r<5.54\), are
disjoint, and \(T\ge0\) on all other bulk pairs. Hence
\begin{equation}\label{eq:finite-credits}
 \Sigma_I S\ge N(D_{\rm cov}+D_{\rm ann}+D_{\rm short})-K_1L^2 .
\end{equation}
Combining this with \eqref{eq:finite-base}, we obtain
\begin{equation}\label{eq:finite-close}
 \begin{aligned}
 E_N&\ge -NC-(K_0+K_1)L^2,\\
 C&=C_0-D_{\rm cov}-D_{\rm ann}-D_{\rm short}.
 \end{aligned}
\end{equation}
Both error constants are independent of \(N\) and \(q\).
Dividing by \(N=L^3\) and taking the lower limit now gives
\(e_{\rm Jel}\ge-C\).
In units of \(10^{-24}\), outward enclosures for the three credits
in this order are
\[
 \begin{gathered}
 \relax [26389357804736,26389357804737],\quad
 [8841080540572,8841080540573],\\
 [13374150907286,13374150907287].
 \end{gathered}
\]
Subtracting the three displayed intervals from the printed base
interval would give a width of four units. Using the exact fractions
indexed in Appendix~\ref{sec:replay} and rounding only the final
difference outwards gives a width of one unit:
\[
 1.448053927419448491963051\le C\le
 1.448053927419448491963052 .
\]
Rounding the cost upwards proves \(e_{\rm Jel}\ge-1.448053927420\).
\end{proof}
These are enclosures of a certificate cost, not two-sided estimates
of the physical energy.

\section{Four restricted obstructions to reducing the certificate cost}
\label{sec:obstructions}
Here \(A\) is the parent cutoff, \(b_j\) a profile threshold,
\(B\) a rounding scale and \(H\) the perturbation in
Section~\ref{sec:fixed-prices}.

Here an obstruction has the form \(C_{\rm test}\ge d\) \emph{for every certificate in
a specified class}. It does not give \(-e_{\rm Jel}\ge d\). In particular,
a price test need not be the pair measure of a point configuration. Our
four lower estimates all exceed \(1.447\), hence the magnitude of the BCC
trial energy; they do not obstruct a different proof of a physical bound.

\paragraph{The classes.}
Let \(f\) be continuous, real, radial and positive definite in three
dimensions, \(q(x)=|x|^{-1}-f(x)\in L^1(dx)\). Here \(\mathcal P\) denotes a price, \(\beta_{\rm p}\) its half-charge and \(g\) a test measure. Given a finite list of
bounded compactly supported Borel radial profiles and constants \(u_j\ge0,\ s_j>0\), take
\[
 \mathcal P(r)=\sum_j u_j a_j(s_jr),\qquad
 \beta_{\rm p}=\tfrac12\sum_j u_j k_j,\qquad
 C_{\rm test}=\tfrac12(f(0)+\textstyle\int q\,dx)+\beta_{\rm p} .
\]
Require \(q\ge \mathcal P\) at the test distances specified below; a pointwise
inequality for \(r\ge .68286\) suffices for them all. Repetitions and
independent fixed scales are permitted. For a radial measure \(m\) put
\(L_j(m)=k_j+\int a_j(s_j r)\,dm\), counting all ordered displacements.
For the pure or catalogue test require \(q\ge \mathcal P\) on \({\rm supp}\,g\);
for the mixture require it also at every nonzero BCC displacement.
The last two tests replace these hypotheses by the ones stated below.
\begin{proposition}[Four restricted cost obstructions]\label{prop:obstructions}
Under the accounting above (without additional real-space credits), the cost \(C_{\rm test}\) obeys the four lower bounds
\[
\begin{array}{@{}l l@{}}
\text{pure or catalogue only}& C_{\rm test}\ge1.447903430984131540\\
\text{catalogue and }P_5,\ \lambda\ge .99&
 C_{\rm test}\ge1.447786676504188376887407\\
\text{fixed decomposition, as below}& C_{\rm test}\ge1.447957983080210719153961\\
\text{new kernel, same fixed prices}& C_{\rm test}\ge1.447939287550400765857106 .
\end{array}
\]
\end{proposition}
The first row with an empty list (\(\mathcal P=\beta_{\rm p}=0\)) applies to pure
screening, but its test only requires \(q\ge0\) on
\(\operatorname{supp}g\); the class in
Section~\ref{sec:theorem} requires it everywhere off the origin.
Each displayed floor is strictly below the cost in our main theorem.
The strict gap proved in this section is between a restricted cost and the BCC
trial magnitude, not between the optimum of pure screening and the new
physical bound.
The last two rows use only the fixed uncredited prices in Section~\ref{sec:pair-prices},
not the later residual recoveries. More precisely, row one allows
arbitrary nonnegative finite combinations of the catalogue profiles
(or bounded compactly supported replacements satisfying the same
minorants and charges below), with any positive scales. Row two
also permits finitely many copies of the specified \(P_5\), each with
its own scale at least \(.99\). It does not allow an arbitrary modified
\(P_5\). Row three retains \(q_*\) as a lower envelope on the test
support, whereas row four retains only \(\mathcal P_*\) there. Neither row
prices a simultaneous change of the fixed weights and the kernel.
These quantifiers describe tests of gross costs; they do not confer
physical validity on any rescaling or modified profile.

\subsection{A finite signed perturbation and the first endpoint}
Write \(g=dx+\eta\), \(\eta=-{\bf1}_{|x|<40}dx+\nu\).
Angles are uniform probabilities. The radial data are indexed in Appendix~\ref{sec:replay}; each pair \((p,z)\) gives \(r=p/10^{12}\), \(y=z/10^{13}\).
There are 44 atoms of radial mass \(ry\) and 509 bands of radial density
\(yt(w-|t-r|)_+/w^2\) in \(dt\), \(w=.075\). Each contributes \(y\)
to the Coulomb integral. Thus \(g\ge0\), supported away from the origin,
and \(D_g=-\frac12\int |x|^{-1}d\eta=1600\pi-\frac12\sum y\).
For the Fourier convention \(e^{-ik\cdot x}\), put \(S_g=1+\widehat\eta\).
We verify \(S_g\ge0\) below. By Bochner's theorem a continuous
positive definite \(f\) has a positive spectral measure \(\mu_f\)
of mass \(f(0)\), with \(f(x)=\int e^{ik\cdot x}\,d\mu_f(k)\).
Fubini applies to the finite signed perturbation, so that
\(\int S_g\,d\mu_f=f(0)+\int f\,d\eta\). Consequently
\[
 C_{\rm test}=D_g+\beta_{\rm p}+\tfrac12\int q\,dg+\tfrac12\int S_g\,d\mu_f
 \ \ge\ D_g+\tfrac12\sum_j u_j L_j(g).
\]
Here majorization is needed on the support of \(g\). For an elementary check of the sign without the representation theorem,
replace \(f\) by \(f_\epsilon(x)=f(x)e^{-\epsilon |x|^2}\).
It is integrable by \(|f|\le f(0)\) and positive definite by the
Gaussian Fourier formula and multiplication by characters.
Testing the quadratic form on a plane wave restricted to a cube,
dividing by its volume and letting its side grow gives
\(\widehat f_\epsilon(k)\ge0\) by dominated convergence of the overlap
fractions (the finite-cube integrals are limits of Riemann sums).
Integrating \(S_g(k)\widehat f_\epsilon(k)e^{-\delta |k|^2}\)
against \(dk/(2\pi)^3\) thus gives a nonnegative number. By Gaussian
convolution, first \(\delta\downarrow0\), then \(\epsilon\downarrow0\)
give \(f(0)+\int f\,d\eta\ge0\), using continuity and the uniform
bound against the finite measure \(|\eta|\).
Neither \(\int f\,dx\)
nor \(\int f\,dg\) is taken separately. The same identity holds for
real even nonradial kernels, with majorization on entire spheres.

For \(k=|k|>0\), the terms of \(k^3 S_g\) are \(k^3\),
\(-4\pi\sin(40k)+160\pi k\cos(40k)\), \(yk^2\sin(kr)\) for atoms,
and \(y[2\sin(kr)-\sin(k(r-w))-\sin(k(r+w))]/w^2\) for bands.
For \(k\ge220\), with \(K=220\), the deviation from unity is bounded by
\[
 \sum_{\rm atoms}y/K+4\sum_{\rm bands}y/(w^2K^3)
       +4\pi(1+40K)/K^3<.735 .
\]
On the 5280 cells \(k=(j+t)/24,\ 0\le t\le1\), expand the trigonometric
terms through degree 26. The sum of the absolute amplitudes including
the maximal polynomial factors, times \(2^{27}/27!\), bounds the
coefficient of the error \(t^{27}\) by \(10^{-10}\). Here every angular
step is at most 2. We include this bound in the degree-27 term.
For clarity on rounding, use \(B=10^{42}\). Degree 52 initial rotations
with flooring have component error below \(2/B\); each multiplication
has norm at most \(1+3/B\) and adds rounding error below \(2/B\).
Fewer than 6000 rotations give vector error below \(90000/B\).
There are fewer than 2000 terms, amplitudes below \(10^8\), and Taylor
multipliers below 8. After products with polynomial factors, the error
budget \(2000(8\cdot10^8+1)90000\cdot230^2\cdot4/B<10^{-16}\)
also covers amplitude flooring and the Machin interval for \(\pi\)
of width below \(10^{-55}\). Debit \(10^{-16}\) per coefficient,
except for the three exact zeros at the origin (there divide by
\(t^3\)). Nonnegative Bernstein coefficients after midpoint subdivisions
prove the claim; continuity covers zero.

\paragraph{Catalogue prices.}
The catalogue consists of the 31025 profiles on 477 parents
of Appendix~\ref{sec:replay}. Only a pointwise lower
envelope is needed here; no geometric feasibility is presumed.
The assertion also holds for any profiles above the following minorants,
with positive threshold \(b_j\) and \(k_j=12\) or \(13\):
\[
 a_j(x)\ge\tfrac72{\bf1}_{x<d_1 b_j}+
 \sum_{i=2}^4{\bf1}_{x<d_i b_j}-{\bf1}_{x<b_j},\quad
 d=\begin{cases}(.909,.916,.937,.946)&k_j=12,\\
 (.913,.918,.933,.933)&k_j=13.\end{cases}
\]
We first check the unrounded cutoffs \((A,a,c,g_0)\) of each
parent at all left-closed steps, using 5.5 as the base short extension below the parent cutoff \(A\),
then round the positive ratios down. For \(Y(t)=g\{|x|<t\}\)
one tests \(k_j+\frac72Y(d_1t)+\sum_{i=2}^4Y(d_it)-Y(t)\ge0\)
at \(t=b_j/s_j\). Before the first band, a drop requires a negative
jump: test the right limit there, combining simultaneous events.
At equality the strict count takes the left limit. Up to \(80\), bound
whole bands at their far and near endpoints for lower and upper counts;
use intervals of width .01, refined to .0001 when necessary, with
explicit exterior volume. Beyond \(80\), the bound
\(\nu(\mathbb R^3)<2(4\pi40^3/3)\) and
\(7(.909^3-1/8)>2(1+2/8)\) suffice using just the first positive term.
This proves the first row without presuming that every algebraic scale
is physically admissible.

\subsection{A second endpoint from neutral BCC sections}\label{sec:bcc-trial}
Let \(\ell=2^{1/3}\), \(p=\ell(1,1,1)/4\), \(Q=[-\ell/2,\ell/2)^3\).
Form an \(n^3\) array of cells
\(\rho=\delta_p+\delta_{-p}-{\bf1}_Q\,dx\) translated by
\(\ell\mathbb Z^3\). Their mass and dipole vanish. The displacement
lattice \(\mathcal L\) is \(\ell/2\) times the integer triples of like
parity; \(m_B\) counts all nonzero displacements by radius. In the finite
neutral identity for \(f\), discard the nonnegative complete \(f\)-field,
subtract the point self term, and replace the ordered \(q\)-sum by
the \(\mathcal P\)-sum \emph{before} taking the limit. Each fixed displacement
is present at a fraction tending to one, and only finitely many contribute
to \(\mathcal P\). Similarly, for each fixed shift the particle fraction in the
shifted cube and the relative overlap volume tend to one, so domination
by \(|q|\) gives the mixed and background terms \(-2\int q+\int q\)
in twice the normalized energy. Thus
\[
 C_{\rm test}\ge D_B+\tfrac12\sum_j u_j L_j(m_B),\qquad D_B=-e_{\rm BCC}.
\]
Only majorization at the BCC distances is used at this endpoint.
No summability assumption on the lattice samples of \(q\) is needed.

\begin{proposition}[BCC trial upper bound and Ewald enclosure]\label{prop:bcc-ewald}
With \(D_B=-e_{\rm BCC}\) the energy per particle of the neutral BCC lattice sections,
\[
 1.444230751526970063601369256\le D_B\le
 1.444230751526970063601369257,
\]
and consequently \(e_{\rm Jel}\le e_{\rm BCC}=-D_B\).
\end{proposition}

\begin{proof}
Split \(1/r\) as
\(\operatorname{erfc}(\alpha r)/r+\operatorname{erf}(\alpha r)/r\).
The first part has integral \(\pi/\alpha^2\) and an absolutely convergent
off-diagonal lattice sum. For the second part integrate
\(2e^{-s^2r^2}/\sqrt\pi\) over \(0<s<\alpha\). For cell displacement
\(R\) the double integral against two copies of \(\rho\) annihilates
all Taylor terms through degree three in the displacement perturbation:
in each term at least one factor has degree at most one. For
\(|R|\ge 2\sqrt3\,\ell\), the fourth derivative remainder is bounded by
a cell constant times \(s^4(1+(s|R|)^4)e^{-s^2|R|^2/4}\), integrable
in \(s\) with bound \(O(|R|^{-5})\). This justifies the section limit
and interchange with the cell sum. Gaussian periodization at fixed
\(s>0\) has zero constant term after pairing; at \(z/\ell\),
\(z\in\mathbb Z^3\setminus\{0\}\), the squared cell transform is
\(4\) for even component sum and zero otherwise. Tonelli applies to the resulting nonnegative terms. In detail,
the factor per cell is divided by two particles and by two for pair
counting, and periodization divides by \(\ell^3=2\). Hence for each
allowed nonzero \(y=z/\ell\) the contribution is
\[
 \frac{4}{4\ell^3}\frac{2}{\sqrt\pi}
 \int_0^\alpha \frac{\pi^{3/2}}{s^3}e^{-\pi^2|y|^2/s^2}\,ds
 =\frac{e^{-\pi|y|^2/h}}{2\pi |y|^2},\qquad h=\alpha^2/\pi.
\] Subtract the included point self
contribution \(\alpha/\sqrt{\pi}\) per particle. Writing \(\mathcal L^*\) for the indicated even-sum lattice in cycles per
unit length gives
\[
 e_{\rm BCC}=
 \sum_{v\in\mathcal L\setminus\{0\}}\frac{\operatorname{erfc}(\alpha|v|)}{2|v|}
 +\sum_{y\in\mathcal L^*\setminus\{0\}}\frac{e^{-\pi|y|^2/h}}{2\pi|y|^2}
 -\sqrt h-\frac1{2h}.
\]
At \(h=1,9/10\), Taylor orders 799 and 800 enclose the exponential
(and its integrated series for the complementary error function) through
squared integer norm 84. Each remaining tail is at most
\(54\cdot85^2(3/8)^{85}<10^{-30}\): the counts are at most \(27n^2\),
the exponents exceed \(n\), and successive majorants have ratio below
\(1/2\). Here \(\operatorname{erfc}(x)\le e^{-x^2}\) for \(x\ge0\)
by shifting the Gaussian tail. We obtain
\(1.444230751526970063601369256\le D_B\le
1.444230751526970063601369257\).

The finite sections are trial configurations with \(N=2n^3\)
in cubes of volume \(N\). The liminf over all integer volumes is no
larger than that on this subsequence, so \(e_{\rm Jel}\le e_{\rm BCC}\).
No existence of the full limit or equality of energies is used.
For context, see \cite{LewinLiebSeiringer}, equations (1)--(2), Theorem~1 and equation (10).
Equation~(10) there quotes only \(-1.4442\) approximately. The
enclosure here uses the two sums above, not that rounded value.
\end{proof}

For catalogue prices use the same cumulative inequalities, now on like-parity
integer vectors with \(T=2b_j/(\ell s_j)\). For \(T\le12\) combine
all jumps at equal rational \(T^2\), testing the value before and after
each jump; the slack is at least \(k_j-8\). Beyond 12, cubical cells
of side two for each parity coset enclose the count at \(u>\rho_0=1.733\)
between \(\pi(u\mp\rho_0)^3/3-1\). The first positive term suffices:
\(7(.909T-\rho_0)^3-2(T+\rho_0)^3\) is positive at 12 and increases
after division by \(T^3\).

\paragraph{Mixture.}
Take the convex combination of the two \emph{inequalities} with BCC
weight \(\theta=.03179\), not a finite perturbation made from the
infinite lattice. For \(P_5(\lambda r)\) with \(\lambda\ge .99\),
no bands, exterior volume or BCC shell other than the first contribute:
the first two radii satisfy \(r_1^6=27/16,\ r_2^3=2\).
Test the five short fees \(77,38,25,18,8.4\) with jumps at
\(.93,1,1.04,1.061\), then \(325(x-1.141)^2-13.8324\) on
\([1.09,1.192]\), then zero, with \(k=181.9636\).
Each short interval includes its left endpoint and excludes its
right endpoint. At the \(g\) atoms split at every scaled knot, test actual values
separately, and minimize each convex quadratic on the closed slab.
For BCC enclose \(r_1\) between \(1.0911236359717213\) and
\(1.0911236359717215\) by sixth powers. Bound the first-shell price
over each resulting product interval by its endpoints, enclosed knots
and vertex; bisect if needed. Beyond all knots the slack is \(k\).
The verified mixed slack exceeds \(7.96\cdot10^{-7}\), including
all jumps. At \(\theta=.03178\), \(\lambda=.999594\) the slack is
negative. We claim no optimal mixing fraction. The \(g\) test alone fails for this enlarged list: the
\(P_5\) slack is negative on a slab near \(\lambda=.998769\).
Since both endpoint inequalities are linear in the finite list of
weights, the same mixture works for any number of independently
scaled copies. The second row follows
from \((1-\theta)D_g+\theta D_B\), without extending the scale range of
any physical geometry lemma.

\subsection{Keeping the original prices}\label{sec:fixed-prices}
Let \(F\) be the fixed screen of the main construction,
\(q_* = 1/r-F\), and \(\mathcal P_*, \beta_*\) its initial aggregate price and
half-cost (the 425 positive ordinary weights and one \(P_5\), before
any further payment). Put \(C_0=(F(0)+\int q_*\,dx)/2+\beta_*\).
For any continuous real even \(H\in L^1\) with \(F-H\) positive definite
and \(H\ge0\) on the support of \(g\), use the identity with
\(f=F-H\), hence \(q=q_*+H\); dropping \(\frac12\int H\,dg\)
and the nonnegative spectral term gives
\[
 C_0-\tfrac12(H(0)-\textstyle\int H\,dx)
 \ge D_g+\beta_*+\tfrac12\int q_*\,dg .
\]
This yields row three; the subtracted amount is at most
\(0.000095944387842362061687\).
Alternatively, for any continuous real even positive definite replacement
\(F'\), \(q'=1/r-F'\in L^1\), \(q'\ge \mathcal P_*\) on that support, the cost
\((F'(0)+\int q'\,dx)/2+\beta_*\) is at least
\(D_g+\beta_*+\frac12\int \mathcal P_*\,dg\), giving row four. No separate
\(P_5\) slack for \(g\) is postulated.

The exact bill is formed before any endpoint is rounded, as in
Appendix~\ref{sec:replay}. For these computations the half-charge \(\beta_*\) is at least
\(0.000478258835247469464454\). At the atoms the ordered prices use
\(x=sr\) for the ordinary steps, \(r\) for \(P_5\), with common multiplier
\(s/M\). The half-integrals there are bounded below by
\(-0.000442402268978243607348\) for \(\mathcal P_*\) and
\(-0.000438181120471472337725\) for \(q_*\).
On all bands and on the exterior both functions are nonnegative.
For \(q_*\) we use the exponential minorant, using
the appropriate lower or upper denominator according to the numerator's
sign. For each band half, subdivide into 15 equal intervals and retain
only the part through \(r=2\). With positive denominator Bernstein
coefficients, the smallest ratio of matching coefficients bounds the
quotient from below by convexity. If necessary use the nonnegative
bound instead. Integrating the quadratic band density exactly gives
at least \(0.000014474381303182027230\) in the half-integral.
All final comparisons use unrounded rational quantities or outward
bounds, not addition of the printed decimal truncations.

The optional cost check is separate from
the physical proof. These tests do not rule out repricing beyond the
specified families, new multi-centre constraints, or a field recovery
that cannot be represented by the stated single-kernel accounting.
Neither physical realizability of \(g\) nor BCC optimality is assumed.

\section[Proof of Theorem~\ref*{cor:strict-separation}]{Proof of Theorem~\ref{cor:strict-separation}}\label{sec:strict-separation}
\begin{proof}
Proposition~\ref{prop:pure-floor} in Appendix~\ref{sec:pure-dual}
applies directly to the class of Section~\ref{sec:theorem}.
Subtracting the two rational endpoints gives, for every admissible \(f\),
\[
 J(f)+\eJ\ge 1.448091799880-1.448053927420
 = 37\,872\,460\cdot10^{-12}>0
\]
by Theorem~\ref{thm:physical}. This comparison requires no minimizer
of the screening cost. The four restricted tests in
Section~\ref{sec:obstructions} play no role in the inequality.
\end{proof}

\section{Conclusion}
The geometric constraints increase the guaranteed gap to pure screening
by \(35\,557\,623\cdot10^{-12}\) over the previous comparison.
The distance from our lower bound to the BCC trial value is approximately
\(0.00382318\). Determining the unrestricted minimum remains open.

\appendix
\section{Active price branches and two reverse counts}
\label{app:active-geometry}
All addresses and parent indices here are zero-based. Intervals use
scaled length \(x=sr\) and include only their left endpoint. Each ordinary column starts with three short-range terms,
two cutoff terms (\(c,g\)) and two arm intervals
(\([a,b),[a,m)\)). Price entries are in units of \(1/320\).
The constants \(k_j\) and weights \(w_j\) are unscaled integers. The following table
partitions the positive columns, not the distinct parent tuples.
Fixed and tight apply to the upper end of the chord fee;
the latter \emph{replaces} the former, never adds a second fee.

\begin{center}
\begin{tabular}{lrrr}
Branch & Fixed & Tight & Other\\ \hline
Plain \(k=12,13\) & & & \(244+1\)\\
\(c\) alone &69&26&\\
Narrow \(g\) alone &8&5&\\
Wide \(g\) alone &0&1&\\
\(c\) and narrow \(g\)&37&10&\\
\(c\) and wide \(g\)&6&2&\\
Angular \(c\) replacement &&&15\\
Special \(k=13\), both labels &&&1\\ \hline
Total &120&44&261
\end{tabular}
\end{center}

The table below gives the reverse test for each active label.
In the first three lines the gate is \((\ell,M_*,u)\);
in the last it is the arm floor, arm cap and lower axis test
for the weighted reversal. All fees are right-continuous,
starting at \(T\) (first angular cut for the last line) and
ending just before \(Y\). The middle cuts are those of
Section~\ref{sec:pair-prices}. Entries are \emph{per label}.
\begin{center}
\small
\begin{tabular}{lll}
Label & Reverse gate & Ordered fee sequence\\ \hline
\(c\), narrow \(g\)&\(1.120,1.173,1.0976\)&\((4,5,4)/4\)\\
Wide \(g\), parent \(\ge437\)&\(1.099,1.1875,1.0976\)&\((4,4,5,4)/4\)\\
Special \(c,g\)&\(1.120,1.17965,1.071\)&\((5,4,5,4)/4\)\\
Angular \(c\)&\(1.095,1.173,1.090\)&\(9q_{j+1}/4\)\\
\end{tabular}
\end{center}
Use the common corner and short-axis tests for every parent.
For an ordinary discounted label with cutoff \(t_0=c,g\), add
\(-1/4\) on \([U,t_0)\) and \(J/4\) on each corresponding
subinterval of \([T,Y)\). Use the ordinary reverse slabs for
\(c\) and narrow \(g\); every active wide \(g\) uses the refined
\(M_*=1.1875\) slabs. Fixed \(Y\) is \(1.76\) for wide \(g\);
otherwise \(1.72,1.75,1.78\) according as \(A\ge1.08\),
\(1.07\le A<1.08\), or \(A<1.07\). Tight uses the rounded
sharp bound. Special \(k=13\) uses both labels with the same
cutoffs and the special slabs. Angular rows retain one \(c\)
discount but substitute the \(9w/4\) steps for the entire
single-chord fee. Plain rows make no changes.

In the table indexed in Appendix~\ref{sec:replay}, each triple \((l,r,n)\)
means \(n/320\) on \([l,r)10^{-8}\) before multiplication
by the row weight. For combined labels the numerator already
includes both. The ordinary cost numerator \(\sum_j k_jw_j\) is
\(925890546976162116964\); physical \(P_5\) is separate.

\paragraph{A common local construction.}
Put the tips at \((0,0,\pm U/2)\) and take five centers
\[
 (\rho\cos(2\pi j/5),\rho\sin(2\pi j/5),0),\qquad
 0\le j<5,\qquad \rho^2=R^2-U^2/4 .
\]
In both examples \(a\le R<m,\ A<U<c\) and
\(U^2<2R^2(1-h_{k+1})\); hence all five centers are dangerous
for each label. The shortest center distance \(D\) satisfies
\(D^2=\rho^2(5-\sqrt5)/2\) and exceeds \(A\). No conflict
removal is needed. Each label therefore has five occurrences,
four covered on the axis and one to transfer. The five gaps tie:
choose the chord between centers 0 and 1 in each account.
On reversal its common lens contains exactly the two tips in
this cloud: all other centers are at least \(D>M_*\) from
the chord ends. Thus there is \emph{one} selected edge per
label, not five or two orientations. The tariff below pays the
uniform capacity, not merely this observed one edge.

\paragraph{Address 29888, parent 466.}
Here \(k=12,\ (a,A,U,R)=(1.095,1.085,1.0976,1.172)\),
\(m=1.17245,\ b=1.18745,\ c=1.12134716,\ g=1.12859715\).
The discount is \(-2/4\) on \([U,c)\) and \(-1/4\) on
\([c,g)\). At the source the total ordered price is
\(10/4-2/4-1=1\), including both negative arm terms.
The tight \(c\) fee has cuts
\[
 (1.18223085,1.32,1.45,1.67003776),\qquad J=(4,5,4).
\]
The tight wide \(g\) fee has cuts
\[
 (1.17775048,1.19,1.31,1.48,1.74518916),\qquad J=(4,4,5,4).
\]
Since \(1.217<D<1.218\), the first \(c\) and second \(g\)
tiers apply. The same chord carries \(4/4+4/4=2\), with no
base terms there.

\paragraph{Address 31022, parent 68.}
Here \(k=13,\ (a,A,U,R)=(1.085,1.07475,1.075,1.177)\),
\(m=b=1.17705,\ c=g=1.09920301\).
The discount is \(-2/4\) on \([U,c)\), so the source price is
\(10/4-2/4=2\) since \(U<a\). Both labels use
\[
 (1.19362701,1.23,1.38,1.50,1.74637902),\qquad J=(5,4,5,4).
\]
Now \(1.230<D<1.231\), so the second tier gives \(2(4/4)=2\)
at the selected chord. In neither example does equality of the
chosen chords merge accounts. These clouds test local counting,
not stationarity or realizability as energy minimizers.

\section{An independent certificate for pure screening}\label{sec:pure-dual}

\begin{proposition}\label{prop:pure-floor}
For every continuous real radial positive-type $f$ on $\mathbb R^3$
with $q(x)=|x|^{-1}-f(x)$ integrable and nonnegative off zero,
\[
 J(f)=\tfrac12\bigl(f(0)+\textstyle\int q\bigr)\ \ge\ 1.448091799880 .
\]
\end{proposition}

\paragraph{Pairing.}
Use $\widehat h(\xi)=\int e^{-i\xi\cdot x}h(x)\,dx$ (inverse factor
$(2\pi)^{-3}$). Let $h$ be bounded, real, radial and integrable,
with $1+h\ge0$ and $1+\widehat h\ge0$. Set
$C(h)=-\tfrac12\int |x|^{-1}h(x)\,dx$.
By Bochner's theorem $f(x)=\int e^{i\xi\cdot x}\,d\mu(\xi)$ for a
positive measure of mass $f(0)$. Hence
\begin{equation}\label{eq:pd-pair}
 2(J(f)-C(h))=\int q(1+h)\,dx+\int(1+\widehat h)\,d\mu\ \ge0.
\end{equation}
Indeed the Coulomb absolute integral is bounded by
$2\pi\|h\|_\infty+\|h\|_1$, and Fubini gives
$\int fh=\int\widehat h\,d\mu$ by evenness. We do not require
$f\in L^1$, a spectral density for $f$, or realizability of $1+h$.

\paragraph{Scalar spectral measure.}
In the rest of this appendix \(F\) denotes a sine transform and
\(S\) a spectral measure, independent of the spatial kernels in
Section~\ref{sec:screen-ledger}.
Use the rational data in \texttt{separation/sep\_dual\_witness.json}: linearly interpolate
the 397 knots and heights (divisors $10^5,10^{14}$) to obtain $y$
vanishing at both ends of $[0,X]$, $X=6.2$, and extend by zero.
Set $F(k)=\int y(x)\sin(kx)\,dx$ and $S_0(k)=1+F(k)/k$,
with $S_0(0)=1+\int xy(x)\,dx$. By parts twice,
$k^2F(k)=\sum_i b_i\sin(kx_i)$, where $b_i$ is left minus right
slope. Thus $F=O(k^{-2})$ at infinity and $F=O(k)$ at zero.
For $G=36$, $K=40$, let $\chi$ be one below $G$, zero above $K$,
and $t^3(10-15t+6t^2)$ between, $t=(K-k)/4$.
On the positive half-line put
\begin{equation}\label{eq:pd-measure}
 S(dk)=(1-\chi)S_0\,dk+\sum_{j=1}^{56} W_j\delta_{q_j}(dk),
 \qquad \Delta=S-S_0\,dk .
\end{equation}
The atom areas $W_j$ are used once, without another taper or shell
factor. Although $S$ has infinite mass, $M(dk)=k(S(dk)-dk)$
has finite total variation. Define the raw profile $u$ by
\begin{equation}\label{eq:pd-raw}
 2\pi^2r u(r)=\int\sin(kr)\,M(dk)
 =\tfrac\pi2 y(r)+\int k\sin(kr)\,\Delta(dk).
\end{equation}
This is ordinary sine inversion of the odd extension of $y$;
both $y$ and $F$ are integrable. The compact correction in
\eqref{eq:pd-raw} gives
$u(0)=y'(0+)/(4\pi)+(2\pi^2)^{-1}\int k^2\,\Delta(dk)$;
no first moment of the full signed measure $M$ is required.
The finite variation of $M$ gives $u=O(1/r)$ at infinity.
We do not use $u$ as an integrable defect.

\paragraph{Regularization.}
The arithmetic below proves $S\ge0$, $1+u\ge0$, with
$a=\min(G,\min_j q_j)>4\epsilon=\delta$, $\epsilon=10^{-18}$.
Let $\rho$ be the density of the sum $T$ of four independent uniforms
on $[-\epsilon,\epsilon]$. Convolve the odd extension of $M$ with
$\rho$; on $k>0$ write its density as $k(S_\epsilon(k)-1)$.
As centered convolution fixes the linear function $k$,
\begin{equation}\label{eq:pd-smooth}
 S_\epsilon(k)=k^{-1}\int_{[a,\infty)}s
 [\rho(k-s)-\rho(k+s)]\,S(ds).
\end{equation}
The second term vanishes; the continuous density $S_\epsilon$ is
nonnegative and identically zero below $a-\delta$, including zero
by extension. For $k>K+2\delta$,
$k(S_\epsilon-1)=\mathbb E F(k-T)=O(k^{-2})$.
Absolute Fubini for the finite odd measure gives
\[
 \int_0^\infty k(S_\epsilon(k)-1)\sin(kr)\,dk=2\pi^2r h(r),
 \qquad h(r)=u(r)\left(\frac{\sin(\epsilon r)}{\epsilon r}\right)^4 .
\]
Put $t=(\sin(\epsilon r)/(\epsilon r))^4$, with $t=1$ at zero.
Since $0\le t\le1$ and $1+u\ge0$, we have
$1+h=(1-t)+t(1+u)\ge1-t\ge0$. At infinity $h=O(r^{-5})$.
Both $h\in L^1(\mathbb R^3)$ and $rh\in L^1(0,\infty)$ follow.
Inverting the last sine identity (both sides integrable and continuous)
gives $k(S_\epsilon-1)=4\pi\int_0^\infty rh(r)\sin(kr)\,dr
=k\widehat h(k)$ for $k>0$. Continuity gives $\int h=-1$ exactly.

\paragraph{Score and cutoff.}
For either $g=h$ or $g(r)=y(r)/(4\pi r)$,
$\int_0^\infty\widehat g(k)\,dk=2\pi^2\int_0^\infty rg(r)\,dr$.
Indeed insert $e^{-bk}$, $b>0$, in the spectral integral.
Fubini holds using $|\sin(kr)|\le kr$ and spatial integrability;
the inner integral of $e^{-bk}\sin(kr)/k$ is $\arctan(r/b)$.
Dominated convergence uses $r|g|$ and the integrable scalar transform
($O(k^{-3})$ at infinity). Thus $C(h)=\pi^{-1}\int(1-S_\epsilon)\,dk$,
while the finite signed difference has score
\[
 D_0=\pi^{-1}\int(dk-S(dk))
 =-\tfrac12\int y+\pi^{-1}\left(\int_0^K\chi S_0\,dk-\sum_j W_j\right).
\]
At cutoff $R>K+2\delta$, integrating \eqref{eq:pd-smooth} gives
$\mathbb E\int_{[a,R-T]}s/(s+T)\,S(ds)$.
Changing its upper limit back to $R$ leaves an oriented correction
$\int_R^{R-T}S_0(s)s/(s+T)\,ds=-T+O(\delta^2/R+\delta/R^3)$
uniformly; the mean tends to zero. Symmetry cancels the linear
shift, and the resulting kernel is integrable against $S$
(bounded away from zero frequency and $O(s^{-2})$ at infinity).
Consequently, with $Y=\sum_i(x_{i+1}-x_i)(|y_i|+|y_{i+1}|)/2$,
\begin{equation}\label{eq:pd-loss}
\begin{aligned}
 0\le\pi(D_0-C(h))&=\int\mathbb E\frac{T^2}{s^2-T^2}\,S(ds)\\
 &\le\delta^2\left(\sum_j\frac{W_j}{q_j^2-\delta^2}
 +\frac{1+Y/G}{G(1-(\delta/G)^2)}\right).
\end{aligned}
\end{equation}
Here $|F|\le Y$ and the continuous part starts at $G$.
The right-hand side is less than $7\cdot10^{-36}$ even before
dividing by $\pi$, so in particular $D_0-C(h)<7\cdot10^{-36}$.

\paragraph{Finite inequalities and tails.}
We specify the producer checks sufficient for the proposition;
the second implementation is a cross-check, not a second credit.
All comparisons below use outward bounds in the supplied routines.
The atom weights are positive, the gap test holds, and $Y<254$.
Since $0\le\chi\le1$, it suffices to check $k+F(k)\ge0$ on $[36,254]$;
above that interval use $k-Y$. For the real tail set
$B=\sum_j W_j q_j$, $V=2K+Y+KXY$. The function $\chi(k)(k+F(k))$
vanishes at both ends and has variation at most $V$ by monotonicity
of $\chi$ and $|F'|\le XY$. Integration by parts in
\eqref{eq:pd-raw} bounds its sine integral by $V/r$.
At $r=78>X$ one has $2\pi^2 r^2>Br+V$ and hence the same
inequality for all larger radii.

On the compact intervals the spectral check interpolates $k+F$ with
degree 10 and mesh $1/8$; the radial check interpolates
$2\pi^2+r^{-1}\int k\sin(kr)\,\Delta(dk)$ with degree 14 and mesh
$1/128$, using even reflection at zero. For degree $2m$ and spacing $d$
the centered nodes $-m,\ldots,m$ on a unit cell $[0,1]$ give a
remainder at most $((m+1)!)^2d^{2m+1}\sup|D^{2m+1}|/(2m+1)!$
by the product of node distances. The respective derivative bounds are
$YX^{11}$ and $(K^2(K+Y)+\sum W_jq_j^2)K^{15}$.
After subtracting error bounds, the radial polynomial is multiplied
by $r$ and $\pi y/2$ added separately on each knot intersection.
Nonnegative Bernstein coefficients after subdivision cover the cells
(including 10,370 radial leaves); use continuity at zero.

For clarity, the closed degree-32 quadrature has panel width $w=1/32$
and absolute normalized weight sum $A$. Write
$\sin(kr)/r=k\int_0^1\cos(krt)\,dt$. The polynomial factors have
degree at most seven; midpoint expansion of the phases through degree
25 therefore costs at most
$(1+A)K^2(K+Y)((X+r)w/2)^{26}/26!$ for the radial band, with the uniform bound evaluated through the
padded sample radius $78+9/128$.
For $\int\chi S_0$, the analogous bound is
$(1+A)KXY(Xw/2)^{28}/28!$ using the cosine representation of
$F/k$; add $KA\,\eta/(1/1024)$ for mesh error $\eta$ of $F$
(the zero node is exact). The routines enclose phases and propagate
rounding and signed interpolation errors by absolute sums.
Exact spline integration, the lower quadrature bound and
\eqref{eq:pd-loss} give $\lfloor10^{12}C(h)\rfloor\ge1448091799880$.
Together with \eqref{eq:pd-pair} this proves the proposition.

\section{Certificate data and verification}\label{sec:replay}

\paragraph{Exact calculations.}
Use Python 3.10 or later with assertions enabled.
Run these commands in \path{04_Exact_Python_Checks/}. The first checks the
physical certificate, the second the pure-screen dual, and the third
the extended inventory and controls.
\begin{verbatim}
python -I -S -B verify_all.py
python -I -S -B separation/checks_separation.py
python -I -S -B portable/run_portable.py
\end{verbatim}
Keep the supplied directory tree intact. The physical check reads
the local modules and \path{data/} tables. The dual check uses its
own \path{separation/} files. The extended tests use \path{portable/}.
The release-level \path{SHA256SUMS} lists the files and digests
under \path{04_Exact_Python_Checks/}. Only the standard library
is required. The optional
\path{checks_obstructions.py} concerns only Section~\ref{sec:obstructions}.

\paragraph{Data dictionary.}
File names in this paragraph are relative to \path{data/}.
In \path{screen_core.json}, read \(c_0,\ldots,c_{144}\) from
\texttt{c}, \(p\) from the single numerator in \texttt{poles},
\(h\) from \texttt{h658} and \(w\) from the last entry of \texttt{mod}.
In \path{screen_transfer.json} divide \texttt{q} by \texttt{scale}
entrywise. The weight--direction pairs are \texttt{terms} in
\path{screen_gram.json}. In \path{geom_g0.json} use \texttt{weights}
at \texttt{idx} and the separate \texttt{u}. The ordinary catalogue
is generated by \path{geom_catalogue.py} in the parent directory,
where \path{p5.py} checks the angular prices. Section~\ref{sec:obstructions} uses
\path{obs_allscales.json}. The independent witness in Appendix~\ref{sec:pure-dual}
is relative to the Python root.

\paragraph{Exact accounts.}
The active rows in \path{tables/active_425.json} specify the
parent, branch, weight and intervals. The script
\path{export_rows.py} checks the merged events against the catalogue.
The wide \(g\) parents have indices 437--476 (starting at zero).
In \path{ledger.py}, \texttt{check\_ledger} forms the exact geometric
bill used also in Section~\ref{sec:fixed-prices}. It adds this bill to
the kernel interval before rounding. Its three rational payments
appear after \texttt{exact} in the output of \path{verify_all.py}
under \texttt{R60}, \texttt{outer} and \texttt{short}, respectively.
The function \texttt{total} subtracts their sum from both working
endpoints. See also \path{05_Review_Logs/verify_all.py.log}.

\paragraph{The 14-point contact data.}\label{app:faces}
In the order of \texttt{faces14\_159}, the cycles read from
\cite[Figure~1, right]{MusinTarasov14} are as follows.
Each word lists consecutive vertices, with the last joined to the first.
\[
\begin{array}{rl@{\qquad}rl@{\qquad}rl@{\qquad}rl}
1 & LBRT & 5 & RFE & 9 & LPXQ & 13 & AEYU\\
2 & LTP & 6 & RBDF & 10 & PAUX & 14 & UYV\\
3 & TAP & 7 & BQD & 11 & XVDQ & 15 & VYFD\\
4 & TREA & 8 & LQB & 12 & XUV & 16 & EFY\\
\end{array}
\]
There are 28 edges, each used twice. The faces at each vertex form
one cycle in its link. Write \(I_x\) for the incident face indices
and \(u_{ix}\) for the angle at \(x\) in face \(i\).
\[
\begin{array}{ccl@{\qquad\qquad}ccl}
 x&I_x&\sum_{i\in I_x}u_{ix}&x&I_x&\sum_{i\in I_x}u_{ix}\\ \hline
L & 1,2,8,9 & 2\pi & X & 9,10,11,12 & 2\pi\\
T & 1,2,3,4 & 2\pi & D & 6,7,11,15 & 2\pi\\
R & 1,4,5,6 & 2\pi & E & 4,5,13,16 & 2\pi\\
B & 1,6,7,8 & 2\pi & U & 10,12,13,14 & 2\pi\\
P & 2,3,9,10 & 2\pi & F & 5,6,15,16 & 2\pi\\
Q & 7,8,9,11 & 2\pi & V & 11,12,14,15 & 2\pi\\
A & 3,4,10,13 & 2\pi & Y & 13,14,15,16 & 2\pi\\
\end{array}
\]
For existence, take the actual maximizing configuration in
\cite[p.~3, Theorem~1]{MusinTarasov14} and assign its spherical interior
angles to these incidences. The sectors partition a full turn at
each vertex by Proposition~3.2(3) there. Parts (1), (2), (4) and (5)
give the angle bounds, triangle values and rhombus identities.
This supplies a witness for \texttt{MT14\_159} at \(\delta_{14}\).
Together with the 13-point configuration and its angle chain in
Section~\ref{sec:mt}, it realizes the four geometric hypotheses
simultaneously. The fifth root uses none of them.
The screen class itself is nonempty: \(f(r)=\operatorname{erf}(r)/r\),
extended continuously at zero, is a positive mixture of Gaussians
by Section~\ref{sec:bcc-trial}, and its deficit
\(\operatorname{erfc}(r)/r\) is nonnegative and integrable.

\paragraph{Proof coverage.}
The following entries are in the Lean namespace \texttt{Jellium.R160}.
Here \(G\) denotes four external geometric inputs and \(S_f\)
the screen hypotheses in Section~\ref{sec:theorem}.
\begin{center}\small
\begin{tabular}{lll}
\hline
Statement & Declaration & Inputs\\ \hline
Theorem~\ref{thm:physical}, 24 places & \texttt{physical\_exact160} & \(G\)\\
Theorem~\ref{thm:physical}, 12 places & \texttt{physical\_decimal160} & \(G\)\\
Theorem~\ref{cor:strict-separation}, strict & \texttt{strict\_separation160} & \(G,S_f\)\\
Theorem~\ref{cor:strict-separation}, quantitative & \texttt{quantitative\_separation160} & \(G,S_f\)\\
Proposition~\ref{prop:pure-floor} & \texttt{all\_screen\_floor160} & \(S_f\)\\ \hline
\end{tabular}
\end{center}
The two \texttt{PaperMax159} inputs specify the maximizing unit
configurations of 13 and 14 points. At their respective attained
angles, \texttt{Source13\_159} gives the chain of Section~\ref{sec:pair-prices} and
\texttt{MT14\_159} the face sectors there. These are the
Musin--Tarasov inputs. The last row uses \texttt{actual\_floor158}
independently of all four. The physical roots state limiting lower bounds.
The interval in Section~\ref{sec:real-credits} encloses the cost
computed from the paper's exact payments.

\paragraph{Top-level specification alignment.}
To allow human referees to audit the formal statement boundaries without
reading internal proof modules, the following table aligns the top-level
Lean definitions referenced by the five roots above with their definitions
in the text (full Lean source excerpts are indexed in
\path{02_Proof_Map/paper_to_lean_map.md}).
\begin{center}\small
\begin{tabular}{@{}p{.26\linewidth} p{.20\linewidth} p{.48\linewidth}@{}}
\hline
Lean symbol & Paper location & Formal content\\ \hline
\texttt{cube125}, \texttt{side132} & \S\ref{sec:theorem} & Closed cube \([0,L]^3\subset\mathbb R^3\) with \(L=N^{1/3}\) (real cube root).\\
\texttt{E127}, \texttt{E\_N132} & \S\ref{sec:theorem} & Neutral energy \(E_v\) (unordered pairs, density one) and full-space injective infimum \(E_N\).\\
\texttt{e\_Jel132} & \S\ref{sec:theorem} & \(\liminf_{N\to\infty} E_N/N\) in \texttt{EReal} along \(N\in\mathbb N\) (\(N=0\) irrelevant).\\
\texttt{Screen143}, \texttt{J143} & \S\ref{sec:theorem}, Prop.~\ref{prop:pure-floor} & Continuous real radial positive-type \(f\) on \(\mathbb R^3\), integrable \(q=v-f\ge0\) off zero, and \(J(f)=\tfrac12(f(0)+\int q)\).\\
\texttt{PaperMax159} & \S\ref{sec:mt} (Lemma~\ref{lem:mt-roots}) & Maximizing unit configurations of 13 and 14 distinct points on \(S^2\) \cite{MusinTarasov13,MusinTarasov14}.\\
\texttt{Source13\_159}, \texttt{MT14\_159} & \S\ref{sec:mt}, \S\ref{sec:replay} & 13-point angle chain and 14-point 16-face cyclic sector conditions at the attained angles.\\ \hline
\end{tabular}
\end{center}

In the table, K means Lean 4 kernel verified, P means exact Python
arithmetic, and A means analytic prose only. A label applies to the
part of the argument specified in its row.
\begin{center}\small
\begin{tabular}{@{}l p{.77\linewidth}@{}}
\hline
Part & Scope of verification\\ \hline
\S\ref{sec:theorem} & K: the five claims above. P: endpoint arithmetic.
A: comparison to the BCC trial.\\
\S\ref{sec:screen-ledger} & K: neutral energy and screening bounds.
P: kernel enclosures and bill. A: the displayed choice of surface majorant.\\
\S\ref{sec:bulk-stability} & K: stability and bulk spacing.
P: cap bounds and nested counts.\\
\S\ref{sec:pair-prices} & K: geometric prices under \(G\).
P: active weights and gates. A: identification of the published diagrams.\\
\S\ref{sec:real-credits} & K: the three credits and limiting bound.
P: interval checks and exact payments. A: the explicit presentation of the boundary constants.\\
\S\ref{sec:obstructions} & A: restricted-class arguments and lattice comparison.
P: optional cost certificates.\\
Appendix~\ref{app:active-geometry} & K: active price inequalities.
P: catalogue expansion. A: correspondence with the printed branch table.\\
Appendix~\ref{sec:pure-dual} & K: independent dual bound.
P: separate witness calculation. A: exposition of the pairing.\\ \hline
\end{tabular}
\end{center}
The energy definition in Section~\ref{sec:theorem}, screening,
stability, active prices (including Appendix~\ref{app:active-geometry})
and credits feed \texttt{thermo\_lower\_actual141} under two spherical
code bounds. The later contact argument supplies those bounds from
\(G\). Section~\ref{sec:obstructions} is independent.
Appendix~\ref{sec:pure-dual} joins the physical result only at separation.

For Proposition~\ref{prop:pure-floor}, the compact quadrature used in
\texttt{all\_screen\_floor160} has 80 panels of width \(1/2\)
and node spacing \(1/64\). The independent Python proof in
Appendix~\ref{sec:pure-dual} uses 1,280 panels of width \(w=1/32\)
and 10,370 radial leaves. Both give the same floor.

\paragraph{From finite volume to the physical root.}
The Lean proof of \texttt{physical\_exact160} uses
\texttt{finite\_lower132}, which for \(N\ge1\) gives
\[
 E_N\ge -N C^{\rm L}-K^{\rm L} L^2,\qquad
 C^{\rm L}=\texttt{C\_hi132},\quad K^{\rm L}=\texttt{K\_tot132}.
\]
This is the form of \eqref{eq:finite-close} with separate majorants.
For example, the boundary count in Lean uses
\(H(d)=1458(d+2)\) in place of \(B_p(1+d)\), and
\(K^{\rm L}=\texttt{K0\_131}+H(7)(\alpha+\varepsilon)+H(13)D_{\rm ann}\).
No numerical comparison of the two surface constants is needed.
For example, \(\pi>3\) gives \(B_p<108\), so
\eqref{eq:credit-constant} and \(D_{\rm ann}<9\times10^{-12}\)
give \(K_1<0.009\). The proof uses only that the surface constants
are finite and independent of \(N\).
The lemma \texttt{thermo\_transfer132} removes \(K^{\rm L}/L\)
in the lower limit. In \texttt{thermo\_lower132},
\texttt{C\_hi\_interval132} bounds \(C^{\rm L}\) from above by
the same 24-place endpoint as in Theorem~\ref{thm:physical}.
Lean uses the 24-place kernel ceiling in this final-cost calculation.
It need not reproduce the narrower intermediate interval for \(C_0\)
in Section~\ref{sec:screen-ledger}.

\paragraph{Cold replay.}
On Ubuntu 24.04 under WSL2 (x86-64), Lean 4.16.0 and Python 3.12.3,
a clean build without project caches produced 2091 project objects and
29 public overlay objects. All 513 checks exited successfully.
The five axiom lists contain only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The contract audit
includes 46 negative signatures.
The recorded build ran \path{cold160/cold_all.py}.
The separate \path{cold160/verify_logs.py} checked its logs against
the receipt. The directory \path{evidence18b/} records streams,
times and exit codes. The \texttt{stages} entries of
\path{receipt.json} give the stage argument lists. Neither is a
transcript of the two top-level shell commands.
The public kit pins Lean and Mathlib to v4.16.0, lists dependency
revisions in \path{public-kit/packages.tsv} and checks public inputs
before compilation. The project archives are pinned by SHA-256.

\paragraph{Audit history.}
In the original driver archive (SHA-256 prefix \texttt{1f381433}),
check \texttt{c0449} confused a printed subset with the full axiom
inventory. The revised archive (\texttt{e0920cb8}) changed only
\path{cold_checks.py} and its checksum manifest, as shown in
\path{gate.diff}. The Lean sources, compilation plan and check list were unchanged.
The 513 successful checks and 46 negative signatures above refer
to the clean run with the revised driver. The original and revised SHA-256 digests, respectively, are
{\small
\begin{verbatim}
1f381433b8acb86aee98c8cd08a14831ded0bd9fe9ed1413cd30296c353ca129
e0920cb84e8996d0430664dad7fae9a2ab67bb7e362a009a53bcf8810bdf12ae
\end{verbatim}
} The R164 corroboration
checks the consistency of the R160 records and the presence of root
evidence. It does not replay the proof. The file \path{attestation.diff}
only updates the archive and input-manifest digests in that tool.

\paragraph{Replay instructions.}
From \path{03_Lean_Supplement/} on a Linux filesystem, use fresh
paths and enable unprivileged user and network namespaces.
\begin{verbatim}
sha256sum -c SHA256SUMS
bash public-kit/prepare_public.sh "$HOME/public-new"
bash reproduce.sh "$HOME/public-new" "$HOME/cold-new"
\end{verbatim}
The wrapper \path{reproduce.sh} was assembled after the run
(syntax-checked only). Full types and logs are indexed in
\path{02_Proof_Map/paper_to_lean_map.md}.

\paragraph{Declaration of AI assistance.}\phantomsection
\addcontentsline{toc}{section}{Declaration of AI assistance}
Large language models assisted with the exploration of proof strategies,
derivations and counterexamples, the search for numerical witnesses,
the development of verification code and Lean~4 proofs, and the
drafting, editing and critical review of the manuscript.
The exact rational checks and the Lean kernel checks are described
in Appendix~\ref{sec:replay}, which distinguishes their scope from
the analytic arguments and the external geometric inputs.
\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\raggedright

\endgroup


\begin{thebibliography}{9}
\bibitem{MusinTarasov13}
O. R. Musin and A. S. Tarasov, The strong thirteen spheres problem,
\emph{Discrete Comput. Geom.} 48 (2012), 128--141.
doi:10.1007/s00454-011-9392-2. arXiv:1002.1439v3, pp.~3, 6,
Figure~1, Remark, Theorem~1 and the definition of \(\rho\)
before Proposition~3.8 (arXiv pagination).
\bibitem{MusinTarasov14}
O. R. Musin and A. S. Tarasov, The Tammes problem for \(N=14\),
\emph{Exp. Math.} 24 (2015), 460--468.
doi:10.1080/10586458.2015.1022842. arXiv:1410.2536v2, pp.~3--4, 6,
Figure~1, Theorem~1, Section~2.1 and Proposition~3.2(1--5)
(arXiv pagination).
\bibitem{LewinLiebSeiringer}
M. Lewin, E. H. Lieb and R. Seiringer, Floating Wigner crystal
with no boundary charge fluctuations,
\emph{Phys. Rev. B} 100 (2019), 035127.
doi:10.1103/PhysRevB.100.035127. Theorem 1 and Eq. (10), arXiv:1905.09138v3.
\bibitem{LN}
E. H. Lieb and H. Narnhofer, The thermodynamic limit for jellium,
\emph{J. Stat. Phys.} 12 (1975), 291--310.
doi:10.1007/BF01012066.
\bibitem{FLS}
R. L. Frank, M. Lewin and R. Seiringer,
Liquid drop model for nuclear matter in the low density limit,
arXiv:2507.14012v2 (13 February 2026).
\bibitem{MN}
C. B. Muratov and M. Novaga, BCC optimality for the three-dimensional
Coulomb lattice energy, arXiv:2610.29732v1 (21 October 2026).
\bibitem{GSI}
Generalised Superintelligence, Lower bounds for jellium, and the limit
of smearing bounds, white paper, 16 November 2026.
\url{https://generalised.si/research/jellium-lower-bounds}.
\bibitem{Eriksson}
L. Eriksson, Breaking the Lieb--Narnhofer and Sari--Merlini Jellium lower
bounds via Laguerre--Gamma spectral duality and two-point crystallization
barriers, AIRR.SCIENCE preprint, version 1, 10 December 2026.
\url{https://airr.science/papers/ARR-2026-1W1EH1548P90182D/versions/v1/}.
\bibitem{PriorScreen}
Ziheng Xu,
\emph{A strict separation for radial screening of three-dimensional
Coulomb jellium}, version 1.0, Zenodo (2026).
\url{https://doi.org/10.5281/zenodo.24929967}.
\end{thebibliography}
\end{document}